\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,fancyhdr}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\hypersetup{hypertexnames=false,
 pdftitle={Optimal-Size Linear Circuits for the Walsh-Hadamard Transform and all Finite Abelian Fourier Transforms},
 pdfauthor={Josh Alman},pdfsubject={Sharp upper bounds for linear Fourier circuits},
 colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue}
\newcommand{\runningsection}{}
\AddToHook{cmd/section/before}{%
  \par\ifdim\pagetotal>0pt \markright{\runningsection}\fi}

\renewcommand{\subsectionmark}[1]{}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt,leftmargin=1.85em}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\question}[1]{\par\medskip\noindent\textbf{#1?}\enspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem*{restatement}{Theorem~\ref{thm:main} (restated)}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tr}{\mathsf T}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\e}{\mathrm e}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newtheorem*{fourierrestatement}{Theorem~\ref{thm:abelian} (restated)}
\begin{document}

\begin{titlepage}
\pagenumbering{roman}
\hypertarget{contents}{}%
\pdfbookmark[1]{Title and abstract}{title}
{\centering
{\LARGE\bfseries Optimal-Size Linear Circuits\\[1pt]
for the Walsh-Hadamard Transform\\[1pt]
and all Finite Abelian Fourier Transforms\par}
\vspace{9pt}
{\large Josh Alman\par}
\vspace{3pt}
Columbia University\par}

\vspace{10pt}
{\centering\textbf{Abstract}\par}
\smallskip
\begingroup\small
\setlength{\parskip}{2pt}
\noindent
We show that the Fourier transform on every finite abelian group of
order $N$ has a linear circuit over $\mathbb C$ of size $O(N\sqrt{\log
N})$. Each gate computes an arbitrary linear combination of two
available values. This matches the lower bound of
OpenAI~\cite{Geom,Fourier} and improves their upper bound of
$O_\epsilon(N(\log N)^{1/2+\epsilon})$ for every $\epsilon>0$.

We reduce the general case, including the discrete Fourier transform
of every length, to the Walsh--Hadamard transform. We prove our bound
for this special case using only rational coefficients. We first
compute many transforms together, allowing each answer to depend on
earlier inputs in a suitable basis of the copies. We then remove these
dependencies to get a circuit for one input.

We build on OpenAI~\cite{Fourier}, Lixi Ye~\cite{Ye}, and the Big O
Speedrun FFT algorithms of Halit Ziya Kartal~\cite{Kar10} and Joseph
Bebel~\cite{Beb}. Their records~\cite{Mam} also credit Vladislav
Kuznetsov, Gigabyte0x1337, Luka Spinoti and Max Petersen. We use
reductions of Good~\cite{Good}, Bluestein~\cite{Blu} and Cooley and
Tukey~\cite{CT}.
\par\endgroup

\vspace{11pt}
{\centering\bfseries\itshape AI Methodology\par}
\smallskip
\begingroup\linespread{1.055}\small\itshape
\setlength{\parskip}{3pt}
\noindent
The algorithm and proof presented here were discovered primarily by
ChatGPT 6.3 Astra. I was actually working using ChatGPT for a different
objective, namely, to find the simplest possible proof that achieves
$O(N(\log N)^{1/2+\varepsilon})$, as part of an ongoing project to
give a human presentation of that upper bound. (This project contains
some of my own ideas, although I wouldn't be surprised if ChatGPT could
also come up with them itself.) Almost two weeks ago, I asked it whether any
ideas from the website bigospeedrun.com could be used to simplify our
algorithm. ChatGPT told me that no, but, some of our simplifications
could apply to and even improve the algorithms on that website. It
quickly achieved $N\sqrt{\log N}\,2^{O(\log^* N)}$.
It was stuck there for almost two weeks and many millions of tokens before finally achieving
the optimal $O(N\sqrt{\log N})$.

The document here is mostly written by ChatGPT. I wanted to post it now
to help anyone else who may be stuck at
$N\sqrt{\log N}\,2^{O(\log^* N)}$. I was stuck there for long enough
that I believed it may be the correct answer and was working for some
time on improving lower bounds instead. I hope this will save others
some time or effort on that last step.
I intend to work on a better, human-written presentation of this result.

I also posted a lean verification of the DFT result to
\href{https://bigospeedrun.com/exact-dft}{https://bigospeedrun.com/exact-dft}.
That verifies a slightly stronger statement, that the algorithm computes
the exact DFT in a specified RAM model in \(O(n\sqrt{\log n})\) total
work, including constructing the circuit, preparing its constants, and
all indexing and memory operations. The RAM model is standard except
that it supplies one root of unity at unit cost, and the algorithm must
compute its order and derive the other constants within the bound.
\par\endgroup

\vspace{10pt plus 1fill}
\newcommand{\entry}[2]{\par\noindent
  \hyperref[#1]{\makebox[1.65em][l]{\ref*{#1}}#2}%
  \nobreak\hspace{.5em}\dotfill\hspace{.5em}\pageref{#1}}
\noindent%
\begin{minipage}[t]{.455\textwidth}
\small\setlength{\parskip}{2pt}
\textbf{Contents}\par\smallskip
\entry{sec:intro}{Introduction}
\entry{sec:overview}{Proof overview}
\entry{sec:tools}{The WHT bound}
\entry{sec:clock}{Intervals of Hamming weights}
\entry{sec:closure}{From many inputs to one}
\entry{sec:clusters}{Applying a sparse matrix}
\entry{sec:fourier}{Reduction to the WHT}
\end{minipage}\hfill
\begin{minipage}[t]{.455\textwidth}
\small\setlength{\parskip}{2pt}
\textbf{Appendices}\par\smallskip
\entry{sec:product}{Short products}
\entry{sec:sorting}{Sorting in a common basis}
\entry{sec:coarse}{The Boolean cube}
\entry{sec:actions}{Encoding the bit flips}
\entry{sec:chirps}{Sharing changes of basis}
\entry{sec:wide}{Kronecker products}
\entry{sec:abelshare}{Sharing Fourier transforms}
\end{minipage}\par
\end{titlepage}
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

In this paper, we show that the Fourier transform on any finite abelian
group of order $N$ can be computed by a linear circuit over $\mathbb C$
of size $O(N\sqrt{\log N})$. We prove the general result by reducing it
to the \emph{Walsh--Hadamard transform} (WHT), the Fourier transform on
the Boolean cube. In particular, the reduction works for the
\emph{discrete Fourier transform} (DFT) of every length $N$, even when
$N$ is prime.

The DFT maps a vector $x\in\mathbb C^N$ to $F_Nx$, where
\[
          (F_Nx)_a=\sum_{b=0}^{N-1}\omega_N^{ab}x_b
          \quad(0\le a<N),\qquad \omega_N:=\exp(-2\pi\mathrm i/N).
\]
Computing the $N$ sums separately takes $\Theta(N^2)$ operations. The
fast Fourier transform of Cooley and Tukey~\cite{CT} computes all of
them in $O(N\log N)$ operations when $N$ is a power of two. Bluestein's
reduction to convolution~\cite{Blu} gives the same bound for every $N$.
How many operations are necessary?

We work with \emph{binary linear circuits} over $\mathbb C$. A gate
computes $au+bv$ for arbitrary $a,b\in\mathbb C$ and two inputs or
earlier gate values $u,v$. Any value may be reused, and an output can be
a scalar multiple of any available value. Write $C(M)$ for the minimum
number of gates needed to compute $x\mapsto Mx$.

If we require all scalars to have absolute value at most one,
Morgenstern's determinant argument~\cite{Mor} gives a lower bound of
$\tfrac12 N\log_2 N$. Indeed, by linearity in one row, a gate can at
most double the largest absolute determinant of $N$ available linear
forms. This determinant starts at one, whereas $|\det F_N|=N^{N/2}$
since $F_N^*F_N=NI$. We will allow arbitrary scalars.

More generally, let $G$ be a finite abelian group of order $N$. A
\emph{character} of $G$ is a map $\chi:G\to\mathbb C\setminus\{0\}$ with
$\chi(u+v)=\chi(u)\chi(v)$. The Fourier transform on $G$ sends $x$ to
the $N$ sums $\sum_{u\in G}\chi(u)x_u$, one per character. For instance,
on $\Z/N\Z$ the characters are $b\mapsto\omega_N^{ab}$ for $0\le a<N$,
giving exactly the DFT.

In 2026, OpenAI~\cite[Theorem~1.1]{Fourier} determined the exponent of
$\log N$ in the linear circuit complexity of all these transforms. For
every fixed $\epsilon>0$ and every such Fourier matrix $M$, they proved
\[
       cN\sqrt{\log N}\ \le\ C(M)\
               \le\ C_\epsilon N(\log N)^{1/2+\epsilon}
\]
for constants $c,C_\epsilon>0$. The lower bound uses the Euclidean
geometry of tensors developed in OpenAI's companion
paper~\cite[Theorem~1.1]{Geom}. They left open whether the upper bound
holds with $\epsilon=0$.

We show that it does over $\mathbb C$.

\newcommand{\fourierclaim}{%
Let $G$ be a finite abelian group of order $N\ge2$. There is a binary
linear circuit over $\mathbb C$ of size $O(N\sqrt{\log N})$ which
computes the Fourier transform on $G$. The implicit constant is
independent of $G$.}
\begin{theorem}\label{thm:abelian}
\fourierclaim
\end{theorem}

Thus $C(M)=\Theta(N\sqrt{\log N})$. The same bound holds on average per
input for any number of independent inputs. Indeed, OpenAI's lower bound
allows the gates to mix the inputs, and for the upper bound we can
simply repeat our circuit.

\subsection{The Walsh--Hadamard transform}

We first prove the bound for $G=(\Z/2\Z)^n$, where $N=2^n$. Here the
Fourier matrix is the \emph{Walsh--Hadamard matrix}
\[
   H_n:=H_1^{\otimes n},\qquad
   H_1:=\begin{pmatrix}1&1\\1&-1\end{pmatrix},\qquad
   H_n[u,v]=(-1)^{\langle u,v\rangle}\quad(u,v\in\{0,1\}^n).
\]
Applying $H_1$ on each bit in turn takes $N\log_2 N$ additions and
subtractions. In 2023, Alman and Rao~\cite[Theorem~1.1]{AR} used matrix
non-rigidity to reduce the operation count to $\tfrac{23}{24}N\log_2
N+O(N)$. Ye~\cite[Theorem~A.1]{Ye} gave an integer circuit with
$O_\epsilon(N(\log N)^{1/2+\epsilon})$ wires for every $\epsilon>0$.
We achieve the following bound with rational coefficients.

\newcommand{\claimtext}{%
Let $n\ge 1$ be an integer and $N:=2^n$. There is a binary linear
circuit of size $O(N\sqrt{\log N})$ which, given $x\in
\mathbb C^N$, computes $H_nx$ using only rational coefficients.}
\begin{theorem}\label{thm:main}
\claimtext
\end{theorem}

Thus complex coefficients save at most a constant factor over rational
ones for the WHT.

\topic{The reduction to the WHT}
Section~\ref{sec:fourier} proves the following more precise statement.
We can compute the Fourier transform on $G$ using $r$ binary linear
gates and calls to the WHT on vectors of lengths
$2^{j_1},\ldots,2^{j_k}$, where
\begin{equation}\label{eq:reduction}
     \sum_{i=1}^k 2^{j_i}\sqrt{j_i}=O(N\sqrt{\log N}),\qquad
     r+\sum_{i=1}^k 2^{j_i}=o(N\sqrt{\log N}).
\end{equation}
Thus any WHT circuit of the size in Theorem~\ref{thm:main} suffices.
All other work is of lower order, even if we charge for copying each
entry into a WHT call.

Both upper bounds have self-contained proofs. The circuits are
nonuniform and can use very large coefficients.

\subsection{Related work}

\topic{The Big O Speedrun records}
Big O Speedrun~\cite{Mam} asks for one program for the exact complex DFT
of every length. It also charges for indexing and preparing scalars from
a supplied root of unity. OpenAI and Kuznetsov~\cite{OK} and
Kartal~\cite{Kar8} obtained bounds of $O_\epsilon(N(\log
N)^{1/2+\epsilon})$ for every $\epsilon>0$.

Bebel~\cite{Beb} obtained a bound of $O(N\sqrt{\log
N}\exp(C\sqrt{\log\log N}))$ and successively reduced $C$ from $6.72$ to
about $2.17$, using natural logarithms. Kartal~\cite{Kar9} reduced the
extra factor to $(\log\log N)^{5/2+\epsilon}$, with a refinement by
Spinoti~\cite{Spin}. Kartal then reduced the exponent of $\log\log N$
to $1+\epsilon$~\cite{Kar10} and to $1/2+\epsilon$~\cite{Kar12}.
On December 30, Kartal~\cite{Kar13} further improved the bound to
\[
              O\left(N\sqrt{\log N}\,2^{69\log^* N}\right),
\]
where $\log^* N$ counts the base-two logarithms needed to reach at
most one. The last two results credit ideas of Bebel and Petersen.

\topic{Ideas used in the proof}
Following OpenAI~\cite[Sections~4 and~5]{Fourier}, we use commuting
operators and smaller transforms on auxiliary indices. We adapt Ye's
construction of short products~\cite[Section~15]{Ye} to work within
intervals of Hamming weights. We also use Ye's method of nesting
computations on a common register~\cite[Section~16]{Ye}.

We restrict Bebel's three passes of subset sums~\cite{Beb} to correct
errors using few additional gates. To share smaller transforms, we use
the signed bit flips, auxiliary labels and cancellation rule of Kartal's
version~10~\cite{Kar10}. We express the rule using changes in a majority
and extend it to roots of unity by a recursion on their orders.

\topic{Outline}
After the overview in Section~\ref{sec:overview},
Sections~\ref{sec:tools}--\ref{sec:clusters} prove the WHT bound.
Section~\ref{sec:fourier} reduces the general case to the WHT.
Appendices~\ref{sec:product}--\ref{sec:abelshare} prove the supporting
lemmas.

\section{Proof overview}\label{sec:overview}

We begin with the WHT. For $N=2^n$ let $W(n)$ be its minimum cost per
entry using rational coefficients. In other words,
$W(n):=C_{\Q}(H_n)/2^n$. We need to show that $W(n)=O(\sqrt n)$. The
usual algorithm gives $W(n)\le n$. Suppose we could reduce to transforms
on $v$ bits, for $v$ a fixed power of $\log n$, with
\[
       W(n)\le C\sqrt{n/v}\,W(v)+C\sqrt n .
\]
Dividing by $\sqrt n$ leaves a factor of $C$ in front of $W(v)/\sqrt v$.
If $C>1$, iterating gives an extra factor of $2^{O(\log^* n)}$. How can
we avoid this loss?

\topic{A relaxation}
We allow errors when computing many transforms together. For instance,
on three inputs we allow
\[
    \begin{pmatrix}
      H_n & 0 & 0\\
      A & H_n & 0\\
      B & C & H_n
    \end{pmatrix}
    \begin{pmatrix}x_1\\x_2\\x_3\end{pmatrix}
    =
    \begin{pmatrix}
      H_n x_1\\
      H_n x_2+A x_1\\
      H_n x_3+B x_1+C x_2
    \end{pmatrix}
\]
for arbitrary $A,B,C$. Each error depends only on earlier inputs. We
allow any number of copies and any errors below the block diagonal, in a
suitable basis of the copies. In a common basis we can add and multiply
such matrices and still get the correct diagonal blocks. Changing basis
might be expensive, so we need to remove the errors without doing so.

\topic{Where the improvement comes from}
Identify bit strings with subsets of $[n]=\{1,\ldots,n\}$. By factoring
a $2\times2$ matrix we reduce to computing $\sum_{T\subseteq S}x_T$ for
every $S$. We first add up the terms with $|T|$ and $|S|$ in the same
interval of $h$ weights, then extend the sums past the cuts.

Why use several copies? For instance, when $n=7$ and $h=2$, take
\[
\begin{array}{c@{\quad}l}
    1 & \{0,1\}\mid\{2,3\}\mid\{4,5\}\mid\{6,7\},\\[2pt]
    2 & \{0\}\mid\{1,2\}\mid\{3,4\}\mid\{5,6\}\mid\{7\}.
\end{array}
\]
Each of the seven cuts occurs once. Similarly, with $h$ copies we have
just $n$ cuts in all. Continuing the sums past them costs $O(n2^n)$
gates per group of $h$ copies, or $O(n/h)$ per entry.

Inside an interval we can add fewer than $h$ elements, leaving as many
as $\sum_{i<h}\binom ni$ possibilities. Following Ye, we split the
calculation into steps. A step adds $2^{O(h)}$ terms, each allowing
insertions from just $O(n/h)$ elements. This leaves $2^{O(\lambda)}$
possibilities per row and column, where $\lambda:=h\log_2(2n/h^2)$. Each
entry participates in $O(1)$ steps on average. In
Section~\ref{sec:clusters} we apply these sparse matrices using WHTs on
$O(\lambda^2)$ bits.

Let $G:=\max_{1\le j\le n}W(j)/\sqrt j$. Then $W(j)\le G\sqrt j$ for all
$j\le n$. If the smaller WHTs use at most $n$ bits, they cost
$O(G\lambda)$ per entry. Adding the cost of continuing past the cuts,
our total cost per entry in the relaxation is
\[
 O\left(\frac nh+G\,h\log_2\frac{2n}{h^2}\right).
\]
Since $1\le G\le\sqrt n$, we can take $h$ close to $\sqrt{n/G}$. The two
terms are about $\sqrt{nG}$ and $\sqrt{nG}\log_2(2G)$, both $o(G\sqrt
n)$ as $G$ grows. Also $\lambda^2=o(n)$, so the smaller transforms fit.
We only need to preserve this little-$o$ bound when we go from many
inputs to one.

Indeed, if $G$ grew without bound, we would get $W(n)=o(G\sqrt n)$.
But whenever $W(n)/\sqrt n$ sets a new record, $W(n)=G\sqrt n$.
Thus the records stay bounded.

\newpage
\question{How can we apply a sparse matrix this cheaply}
This is the main technical difficulty. We reduce to summing the values
at the $m$ neighbors of each vertex of the Boolean cube. We give each
bit a $d$-bit address for $d=O(\log m)$. A path in a $d$ by $d$ array
spells this address, selecting one position in each row and passing
through it in one of two ways.

There are two issues. First, we want the steps to commute so we can do
them all by a single Kronecker product. We construct two families of
permutations which commute except for $O(d)$ pairs. An extra bit for
each such pair of steps lets us enforce commutation. Second, a
conflicting pair of rows could give $d^2$ pairs of positions. This would
give $O(d^3)$ bits for a WHT. We need $O(d^2)$. We group the paths so
that within a group each row uses only $\kappa$ positions, for a large
constant $\kappa$. There are $2^{O(d/\kappa)}$ groups. Sharing the WHTs
among these groups leaves a bounded number of smaller sparse problems in
which $d$ drops to $O(d/\kappa)$. Hence their costs sum geometrically.

\question{How do we get back to one input}
We use the reduction in our first recurrence just a \emph{constant}
number of times. The many inputs to a smaller transform can then fit
inside a single larger one. Where does the factor $\sqrt{n/v}$ come
from, and how do we remove the errors?

Think of the desired transform as a product of $a$ commuting matrices,
with $a$ about $n/v$. We keep track of subsets of $[a]$. Deleting an
element applies the corresponding matrix, so that deleting all the
elements of a set applies their product. We show how to restrict the
three-pass identity of Bebel~\cite{Beb} so that we can start with sets
of size within $\sqrt a$ of $a/2$, a constant fraction of all subsets,
and still get the product of all $a$ matrices.

After $k$ deletions we need to work only on subsets of size at most
$a/2+\sqrt a-k$. A set of size $a/2$ participates in about $\sqrt a$
steps. The same bound holds on average since the standard deviation of
the size is $\sqrt a/2$. The key to getting the cost we want is to
compute the sum over all choices for the next deletion at about the cost
of \emph{one} smaller transform.

Each of the three passes uses the exponential of a sum $T$. We arrange
that the sum $\widetilde T$ computed with errors commutes with $T$. Thus
we can correct $\exp(\widetilde T)$ by multiplying by
\[
    \exp(T-\widetilde T)
      = I+(T-\widetilde T)+\frac{(T-\widetilde T)^2}{2!}+\cdots.
\]
For three diagonal blocks the displayed terms already suffice, since
$T-\widetilde T$ is strictly block triangular. In general we need so few
terms that we can afford to apply $T$ itself in each of them.

\question{What changes for the DFT}
Suppose we reduce a DFT of length $2^n$ to layers of WHTs and diagonal
scalings, with layer $i$ transforming $s_i$ bits. Even if $\sum_i
s_i=O(n)$, applying Theorem~\ref{thm:main} at every step gives a bound
of $O(\sum_i\sqrt{s_i})$ per entry. For instance, the radix-two FFT of
Cooley and Tukey~\cite{CT} has $n$ steps with $s_i=1$, giving only
$O(n)$.

We adapt the reduction of OpenAI~\cite[Sections~6 and~8]{Fourier} to get
many small cyclic factors, stopping after a constant number of steps. To
apply these factors on a triangular batch, we move them through one
common index, as in Ye~\cite[Section~16]{Ye}. We put the computation for
each factor inside the preceding one. Once the number of possible values
of the intermediate indices has fallen far enough, we can afford to
compute the remaining factors directly. The other parts of the circuit
use our sparse matrix bound.

To return to one input, we need to share smaller Fourier transforms
among many sums. For the Walsh--Hadamard transform we use a polynomial
in which every sign occurs an odd number of times per monomial. For
instance, three copies of a sign $k$ give $k^3=k$. For a general phase
we must multiply by $k^{-2}$ to correct this term. We choose our small
cyclic orders to be powers of two, so each correction halves the order
of the phase. We also make the lists in these corrections shorter, so
that their costs sum geometrically.

\section{Preliminaries and proof of the Walsh--Hadamard bound}\label{sec:tools}

\topic{Notation}
All logarithms are base two. For Theorem~\ref{thm:main} we construct
matrices with rational entries. The resulting identities apply to
arbitrary complex inputs. We write $[n]:=\{1,\ldots,n\}$, $[P]$ for the
indicator of a condition $P$, and $|x|$ for the Hamming weight of a bit
string $x$. We add bit strings over $\F_2$. We index the coordinates of
a bit by $0,1$ in this order. The matrix $e_b e_a^\tr$ sends the
standard basis vector $e_a$ to $e_b$ and all other basis vectors to
zero. Matrices act on column vectors, and $[A,B]:=AB-BA$.

The direct sum $A\oplus B$ applies the two matrices on separate inputs.
The Kronecker product $A\otimes B$ acts on two indices of the same
array, with $(A\otimes B)[(i,j),(k,l)]=A[i,k]B[j,l]$. We often omit
identity factors, writing $X_i$ for the matrix which flips bit $i$, and
$Z_i$ for the diagonal matrix with entry $(-1)^{x_i}$.

\subsection{Counting gates on many inputs}\label{sec:pricing}
A \emph{batch} consists of $J$ independent inputs for a matrix $B$ of
order $D$. An exact circuit computes $I_J\otimes B$. Its \emph{cost per
entry}, or simply \emph{cost}, is the gate count divided by $JD$. A call
on $D'$ entries has \emph{relative volume} $D'/(JD)$ and contributes its
cost times this fraction. We count a layer of parallel applications of
the same matrix by its total volume. For example, applying $H_j$ on $j$
bits of an $n$-bit array means $2^{n-j}$ separate transforms, with total
relative volume one.

A \emph{register} is an extra index for copies. For instance, $b$ bits
index $2^b$ copies. Restoring the register means acting by the identity
on this factor for arbitrary inputs. In particular, we cannot assume
that the extra entries start at zero.

A \emph{weighted partial permutation} has at most one nonzero per row
and column. Applying one is free since we can include the scaling in the
next gate or readout. Adding two arrays costs one gate per entry.

By padding the last group with zeros, we can use an exact circuit on any
larger batch, at most doubling the cost. If a submatrix gives the
desired map on a fraction $\eta$ of the copies, we can fill unused
inputs with zeros and repeat at most $\ceil{1/\eta}$ times.

\topic{Triangular computations}
A circuit \emph{computes $B$ on a triangular batch} if in some basis of
the $J$ copies its matrix is block lower triangular with diagonal blocks
$I_{J_i}\otimes B$, $\sum_i J_i=J$. The number of blocks is the
\emph{length}. For instance, the three-input example in
Section~\ref{sec:overview} has length three. Repeating it $m$ times
gives $3m$ copies and still length three by grouping corresponding
blocks. The basis change acts only on the copies. We use it to prove
identities, and never have to perform it.

To use such a circuit for $B$ in a larger calculation, give every wire a
copy index and perform all other operations independently for each copy.
Every diagonal block gives the intended calculation by block
triangularity. The other operations retain their cost per entry. If we
restrict a call to fewer data indices, we still keep all $J$ copies. We
count $\ceil{\log J}$ bits to index them.

We can reuse the same triangular circuit throughout. When we need
different triangular circuits, give each its own copy index. For lengths
$H_1,\ldots,H_s$ we may use length $1+\sum_i(H_i-1)$ by ordering tuples
of block indices by their sum. No index decreases, so on equal sums none
changes. When substituting into an already triangular calculation, put
the new blocks first in lexicographic order. Each new diagonal block
then gives the old calculation.

\topic{Batch size}
Write $E_0(x):=x$ and $E_{i+1}(x):=2^{E_i(x)}$. We call a bound
\emph{elementary} in $x$ if it is at most $E_h((2+x)^c)$ for some
fixed $h,c$. A product of an elementary number of sizes with a common
elementary bound is still elementary. When we use recursion we check
that the height $h$ stays bounded.

\subsection{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Recall that $W(n)=C_{\Q}(H_n)/2^n$. To see how far we are from the
desired bound, put
\[
                G(n):=\max_{1\le j\le n}\frac{W(j)}{\sqrt j}.
\]
We want to show that $G$ is bounded. We know $1\le G(n)\le\sqrt n$ since
$W(1)=1$ and $W(j)\le j$. Sections~\ref{sec:clock} and~\ref{sec:closure}
prove the following two propositions, respectively.

\begin{prop}[Many inputs]\label{prop:smallcoefficient}
If $G(n)\to\infty$, we can compute $H_n$ on a triangular batch of
elementary size in $n$ at cost $o(\sqrt n\,G(n))$ per entry.
\end{prop}

\begin{prop}[One input]\label{prop:single}
If we can compute $H_n$ on a triangular batch of elementary size in $n$
at cost $o(\sqrt n\,G(n))$ per entry, then $W(n)=o(\sqrt n\,G(n))$.
\end{prop}

\begin{restatement}
\claimtext
\end{restatement}

\begin{proof}
Suppose $G$ is unbounded. Since it is nondecreasing, it tends to
infinity. By Propositions~\ref{prop:smallcoefficient}
and~\ref{prop:single}, $W(n)/\sqrt n=o(G(n))$. However, whenever
$G(n)>G(n-1)$ we have $W(n)/\sqrt n=G(n)$, and this happens for
arbitrarily large $n$. Thus $G$ is bounded, proving
Theorem~\ref{thm:main}.
\end{proof}

\section{Sums over intervals of Hamming weights}\label{sec:clock}

\subsection{The subset sums}
To prove Proposition~\ref{prop:smallcoefficient}, identify a bit string
with its set of ones. Let $Z[S,T]:=[T\subseteq S]$ for
$S,T\subseteq[n]$. On bit $i$, let $E_i^+$ send $e_0$ to $e_1$ and $e_1$
to zero. We call this a \emph{rise}. By checking one bit,
\[
 Z=\begin{pmatrix}1&0\\1&1\end{pmatrix}^{\otimes n}
   =\prod_{i=1}^n(I+E_i^+),\qquad
 H_n=Z\diag\big((-2)^{|S|}\big)Z^\tr .
\]
Complementing all the bits interchanges $Z$ and $Z^\tr$. Thus it
suffices to compute $Z$.

Fix an integer $1\le h\le\sqrt n$. On copy $c\in\{0,\ldots,h-1\}$,
partition the weights $0,\ldots,n$ into intervals on which
$\floor{(|S|+c)/h}$ is constant, as in Section~\ref{sec:overview}. We
first sum over $T\subseteq S$ for which $|T|$ and $|S|$ lie in the same
interval. We then extend the contribution of each interval past its
right endpoint.

\subsection{Working inside the intervals}
Let $\bar E_i^+$ be the rise on the $h$ copies which returns zero
whenever it would cross a cut. The product $\prod_{i=1}^n(I+\bar E_i^+)$
gives exactly the sums within intervals. Indeed, a path from $T$ to $S$
only adds elements. It crosses a cut if and only if its endpoints are in
different intervals, independently of the order. Thus the $\bar E_i^+$
still commute.

\question{How sparse is this product}
Fewer than $h$ elements can be added. Each row and column thus has at
most $\sum_{i<h}\binom ni$ nonzeros. We call a matrix with at most $t$
nonzeros per row and column \emph{$t$-sparse}.
Section~\ref{sec:clusters} gives the following bound.

\begin{lemma}[Sparse matrices]\label{lem:sharp}
Let $t,D$ be positive integers and put $s:=\log(2t)$. For every
$t$-sparse $D\times D$ rational matrix there is a triangular computation
of batch size elementary in $t,D$ and cost at most
\[
                       Cs\,G(\ceil{Cs^2})
\]
for an absolute constant $C$.
\end{lemma}

Why not apply this lemma right away? For $h$ close to $\sqrt n$, our
bound $\sum_{i<h}\binom ni$ gives $s$ of order $\sqrt n\log n$. Thus
$Cs^2$ could exceed $n$, and we would need a bound on
\emph{larger} transforms. We want to replace $n$ by $O(n/h)$
inside the binomial coefficient.

\topic{Short products}
An \emph{involution} is a matrix whose square is the identity. To
multiply $k$ commuting involutions we will use products of $O(\sqrt k)$
of them at a time.

We call the extra copy indices \emph{controls}. A \emph{shear} $y\gets
y+Bx$ adds a linear function of the entries on one set of control labels
to the entries on a disjoint set, leaving all other entries unchanged.

\begin{lemma}[Short products]\label{lem:prod}
Let $V_1,\ldots,V_k$ be commuting rational involutions on the same
space, where $k\ge1$. With $a=O(k)$ control bits we can apply
$I_{2^a}\otimes\prod_{i=1}^k V_i$ by permutations and signs of the
controls and $k^{O(1)}$ shears. In each shear $y\gets y+Bx$,
\[
       B=\sum_{j=1}^R M_j\otimes\prod_{i\in J_j}V_i,\qquad
       R\le 2^{C\sqrt k},\qquad J_j\subseteq[k],\qquad |J_j|\le C\sqrt k,
\]
where the $M_j$ are weighted partial permutations of the controls. If
$\rho$ is the fraction of the $2^a$ labels in $x$ and $y$ together, then
$\sum_{\text{shears}}\sqrt\rho\le C$. Here $C$ is absolute and all
choices depend only on $k$.
\end{lemma}

We prove this in Appendix~\ref{sec:product}. For now we only need
$\sum\rho=O(1)$, so a control label participates in $O(1)$ shears on
average. Section~\ref{sec:closure} uses the square root bound.

\topic{Applying the two lemmas}
Divide the $n$ bits into $h^2$ groups $A_j$ of size at most
$k:=\ceil{n/h^2}$. On each group put
\[
          V_j:=P_j\prod_{i\in A_j}(I+\bar E_i^+),
          \qquad P_j[S,S]:=(-1)^{|S\cap A_j|},
\]
where $P_j$ is diagonal. These matrices commute and are involutions.
Indeed, conjugating by $P_j$ replaces each factor in its group by
$I-\bar E_i^+=(I+\bar E_i^+)^{-1}$ and fixes the factors in all other
groups. Thus we want $\prod_j V_j$ up to a sign at each output.

Apply Lemma~\ref{lem:prod} to the $h^2$ involutions. Each term in a
shear now uses at most $Ch$ groups, hence at most $Chk$ bits. Still
fewer than $h$ bits can rise. The number of nonzeros per row and column
in one term is therefore at most
\[
     \sum_{i<h}\binom{Chk}i
       \le k^h(1+1/k)^{Chk}\le (\e^C k)^h .
\]
We round absolute constants up to integers. With at most $2^{Ch}$ terms,
each weighted by a partial permutation, the shear has sparsity at most
$2^{O(\lambda)}$ for $\lambda:=h\log(2k)$. Apply Lemma~\ref{lem:sharp}
on the controls used by the shear, padding to a square matrix with
zeros. Since the relative volumes sum to $O(1)$, the total cost is
\begin{equation}\label{eq:shortcost}
                       O\big(\lambda G(\ceil{C'\lambda^2})\big).
\end{equation}
The batch size is elementary in $n$. Indeed, there are $O(h^2)$ control
bits, and only polynomially many calls on orders at most
$h2^{n+O(h^2)}$. We can give each call a separate copy index.

\subsection{Continuing past the endpoints}

Take an interval ending at $j-1$. Write $L_j$ for the projection which
zeros all coordinates of weight at least $j$, and put $v_T:=Ze_T$. On an
input $e_T$ with $|T|$ in our interval, we have computed $L_jv_T$. We
want $v_T$.

For instance, with $n=4$, $h=2$ and $c=0$, we sum within the intervals
$\{0,1\},\{2,3\},\{4\}$. On input $e_{\{1\}}$ we get just $e_{\{1\}}$.
We want a one at each of the eight sets containing $1$. All seven
missing entries have weight at least two.

We use a second projection $B_j$, this time in the basis of columns of
$Z$. Set $B_jv_S:=[|S|\ge j]v_S$. The columns $v_S$ with $|S|\ge j$ form
a basis for the vectors supported on weights at least $j$, since $Z$ is
lower triangular with ones on the diagonal in order of increasing
weight. Thus $B_j$ fixes the difference $v_T-L_jv_T$ and kills $v_T$. In
other words,
\begin{equation}\label{eq:project}
              (I-B_j)L_jv_T=v_T\qquad (|T|<j).
\end{equation}
By linearity, applying $I-B_j$ to the output on this interval gives its
entire contribution, even at weights beyond the interval.

We can now add these contributions, leaving the last interval on each
copy unchanged. Each $j\in[n]$ occurs exactly once, on copy
$c\equiv-j\pmod h$. How can we apply all $n$ projections without already
knowing how to apply $Z$?

\begin{lemma}[Sorting]\label{lem:cutoff}
Let $T_1,\ldots,T_n$ be $D\times D$ rational matrices, diagonal in a
common basis with entries zero and one. Suppose their direct sum takes
$O(nD)$ gates. Define $B_j$ in the same basis to have diagonal entry one
where at least $j$ of the $T_i$ have entry one, and zero elsewhere. Then
we can compute $\bigoplus_{j=1}^n B_j$ on a triangular batch of
elementary size in $n,D$ at cost $O(1)$ per entry.
\end{lemma}

For instance, on a common basis vector where the three entries are
$0,1,0$, the new entries are $1,0,0$. The difficulty is that we have no
cheap way to change to the common basis. We prove the lemma using sparse
linear equations in Appendix~\ref{sec:sorting}.

Take $T_i$ diagonal in the basis of columns of $Z$, with $T_i v_S=[i\in
S]v_S$. This is cheap in the original basis too, since on bit $i$ it is
just
$\left(\begin{smallmatrix}0&0\\-1&1\end{smallmatrix}\right)$,
as we see by conjugating $\diag(0,1)$ by the one-bit subset sum matrix.
Thus the sorting lemma gives exactly the $B_j$ in~\eqref{eq:project}.
Computing all projections and adding the answers for each copy takes
$O(n2^n)$ gates per repetition. Dividing by the $h2^n$ entries gives
cost $O(n/h)$.

\begin{proof}[Proof of Proposition~\ref{prop:smallcoefficient}]
Take $h:=\floor{\sqrt{n/G(n)}}$. Since $1\le G(n)\le\sqrt n$, we have
$k=\Theta(G(n))$. By assumption $G(n)\to\infty$, so
\[
    \frac{\lambda}{\sqrt n}=
    O\left(\frac{\log(2G(n))}{\sqrt{G(n)}}\right)=o(1).
\]
Hence $\ceil{C'\lambda^2}\le n$ for sufficiently large $n$, and
\eqref{eq:shortcost} is $o(\sqrt n\,G(n))$. The continuation costs
$O(n/h)=O(\sqrt{nG(n)})$, also $o(\sqrt n\,G(n))$. Two applications of
$Z$ and a diagonal give the claimed bound for $H_n$.
\end{proof}

\section{From a triangular batch to one input}\label{sec:closure}

Assume we can compute $H_n$ on a triangular batch of elementary size at
cost $o(\sqrt n\,G(n))$. There are two difficulties. The batch may be
much larger than the transform we want to compute, and the entries may
have errors. We address both with one reduction from $n$ bits to about
$n/g$ bits at a cost of $O(\sqrt g)$ smaller transforms.

\subsection{A product from a sum}\label{sec:reduction}
Recall that if $A$ is nilpotent, meaning $A^r=0$ for some $r$, its
exponential $\e^A:=\sum_{k\ge0} A^k/k!$ is a finite sum. If $A,B$ are
commuting nilpotent matrices, $\e^{A+B}=\e^A\e^B$ by the binomial
theorem.

We first prove the three-pass identity of Bebel~\cite{Beb}. Let
$R_1,\ldots,R_a$ be commuting involutions and $V:=\prod_i R_i$. On $a$
extra bits representing a subset of $[a]$, use the rises $E_i^+$ of
Section~\ref{sec:clock}. Their transposes $E_i^-$ delete $i$ if it is
present and return zero otherwise. Put
\[
                   U:=\sum_i E_i^+\otimes R_i,\qquad
                   D:=\sum_i E_i^-\otimes R_i .
\]
Write $Z$ for the parity sign and $F$ for complement on the subset bits.
Since an insertion on one bit squares to zero, $\exp(E_i^+\otimes
R_i)=I+E_i^+\otimes R_i$, and similarly for deletion. On this bit,
\[
 \begin{pmatrix}I&0\\R_i&I\end{pmatrix}
 \begin{pmatrix}I&0\\0&-I\end{pmatrix}
 \begin{pmatrix}I&R_i\\0&I\end{pmatrix}
   =\begin{pmatrix}I&R_i\\R_i&0\end{pmatrix}
   =\begin{pmatrix}0&R_i\\R_i&0\end{pmatrix}
    \begin{pmatrix}I&0\\R_i&I\end{pmatrix}.
\]
Factors from different bits commute. Multiplying over $i$ gives $\e^U
Z\e^D=FV\e^U$, or equivalently
\[
                         V=F\e^U Z\e^D\e^{-U}.
\]
Thus we only have to exponentiate sums. For instance, for $a=2$ and
deletion, an input $v$ on $\{1,2\}$ gives
\[
    D(e_{\{1,2\}}\otimes v)
        =e_{\{2\}}\otimes R_1v+e_{\{1\}}\otimes R_2v,\qquad
    \tfrac12D^2(e_{\{1,2\}}\otimes v)
        =e_\varnothing\otimes R_1R_2v .
\]
The two orders of deletion give the same term. In general the $k!$
orders account for the denominator in the exponential. Computing all its
terms directly could take $a$ applications of the sum. We want to pay
for $O(\sqrt a)$.

Since $V$ leaves the subset index alone, we can compute it on a constant
fraction of the subsets. Let $P$ keep weights within $\sqrt a$ of $a/2$.
By Chebyshev's inequality this retains at least $3/4$ of all subsets
since the weight of a uniform subset has variance $a/4$. Since weights
only rise in $\e^{-U}$ and $\e^U$, a path between two retained weights
cannot leave the interval and return. Thus $P\e^U P\e^{-U}P=P$. Using
$\e^U Z\e^D=FV\e^U$ and $FP=PF$, we get
\begin{equation}\label{eq:sweep}
  F P\e^U Z\e^D P\e^{-U}P
      = F P F V\e^U P\e^{-U}P = VP .
\end{equation}
We have inserted a projection between two passes. Now each exponential
has one endpoint near the middle of the cube.

\topic{The square-root saving}
Let $u$ be the largest retained weight. Write $I_k$ for the subsets of
weight at most $u-k$, and $[I_k]$ for the diagonal projection onto them.
For $\e^D P$ compute
\[
 d_0=Px,\qquad d_{k+1}=[I_k]D[I_k]d_k,\qquad
 \e^D P x=\sum_{k=0}^{u} d_k/k!.
\]
Indeed, $d_k=D^kPx$ is supported on $I_k$, and $D$ lowers the weight by
one. For $P\e^{\pm U}$ work backwards by
\[
        y_{u+1}=0,\qquad y_k=[I_k](x/k!\ \pm U y_{k+1})
                           \quad (k=u,\ldots,0).
\]
Unrolling the recurrence gives $P y_0=P\e^{\pm U}x$. Indeed, only
entries in $I_{k+1}$ can rise into $I_k$, and powers higher than $u$
cannot reach $P$. In either direction it thus suffices to restrict the
matrix on both sides to $I_k$ at step $k$.

How much do these restrictions save? For the weight $W$ of a uniform
random subset, the total relative volume is bounded by
\begin{equation}\label{eq:volume}
          \sum_{k=0}^u\Pr(W\le u-k)
             =\E (u-W+1)_+
             \le 1+\sqrt a+\E|W-a/2|=O(\sqrt a).
\end{equation}
Here $x_+=\max(x,0)$, and Cauchy--Schwarz gives $\E|W-a/2|\le\sqrt a/2$.
Packing copies into $P$ costs only a constant factor.
\topic{Correcting a triangular computation}
For $T=U$ or $D$, suppose a cheaper map $\widetilde T$ on a triangular
batch of length $H$ has $T$ on the diagonal, commutes with $T$ and
changes weight by one in the same direction. Then $\Delta=T-\widetilde
T$ is strictly block triangular. Hence
\begin{equation}\label{eq:correction}
               \e^T=\e^{\widetilde T}\e^\Delta
                     =\e^\Delta\e^{\widetilde T},\qquad \Delta^H=0 .
\end{equation}
For $\e^D P$ apply the correction last, and for $P\e^{\pm U}$ apply it
first, using $\exp(-\Delta)$ for the negative sign. This puts the
cheaper exponential next to $P$ in each case, so we can still use the
volume bound~\eqref{eq:volume}. Each correction uses at most $H$ calls
each to $T$ and $\widetilde T$ on the full array. Thus only $H$
determines how many expensive calls we need, and we get the exact answer
on every copy.

\subsection{Sharing smaller Walsh--Hadamard transforms}\label{sec:shared}

We will choose the $R_i$ so that applying $U$ and $D$ amounts to adding
many smaller Walsh--Hadamard transforms. It will help to write each of
these in a form diagonal in the Walsh basis.

The columns of $H_n$ give a basis, with one vector $((-1)^{\xi\cdot
u})_u$ for each \emph{frequency} $\xi\in\F_2^n$. For instance,
translating $u$ by $\delta$ multiplies this vector by
$(-1)^{\xi\cdot\delta}$.

Pair the data bits and write $(\xi_i,\eta_i)$ for the two Walsh
frequency bits of pair $i$. For a subset $Q$ of the pairs, define the
\emph{chirp} $K(Q)$
by the multiplier
\[
                       (-1)^{\sum_{i\in Q}\xi_i\eta_i}.
\]
In particular, chirps are commuting involutions and their product
corresponds to taking the symmetric difference of their sets. The chirp
acts as the identity on the pairs outside $Q$. If $f=|Q|$, its matrix on
the selected pairs in the original basis is
\begin{equation}\label{eq:chirp}
             K(Q)[(u,v),(u',v')]=2^{-f}(-1)^{(u+u')\cdot(v+v')}.
\end{equation}
Indeed, in the inverse Walsh transform the sum over $\eta$ is zero
unless $\xi=v+v'$, in which case it is $2^f$. Expanding the exponent on
the right gives two diagonal signs and the cross terms $u\cdot v'+v\cdot
u'$. Hence $K(Q)$ and $H_{2f}$ differ only by diagonal scalings and a
swap of the halves.

Suppose we want a sum of $2^q$ chirps, each on $qb$ pairs. We can apply
them one at a time using $2^q$ transforms on $2qb$ bits each. The next
lemma lets us use a constant number of transforms, at the expense of
increasing the number of bits to $4q^2b$ and applying some sparse
matrices. We prove it in Appendix~\ref{sec:chirps}.

\begin{lemma}[Sharing Walsh transforms]\label{lem:shared}
For integers $q,b\ge1$, let $P_j$ be weighted partial permutations on
controls and let $Q_j$ be sets of at most $qb$ pairs of data bits,
possibly overlapping. To compute
\[
                   T=\sum_{j=1}^R P_j\otimes K(Q_j),\qquad R\le2^q,
\]
the following suffice, with absolute constants.
\begin{itemize}
\item Walsh transforms of the single width $v=4q^2b$ on extra
bits called cells, at bounded total relative volume.
\item A bounded number of $2^{O(q)}$-sparse calls at bounded total
relative volume, and $O(1)$ further cost.
\item $O(v)+2^{O(q)}$ extra bits in all, restored at the end.
\end{itemize}
Suppose we keep the sparse calls exact and use one common triangular
computation for the cell transforms. The resulting map has the form
\begin{equation}\label{eq:error}
                  \widetilde T=\sum_j P_j\otimes F_j ,
\end{equation}
with the correct diagonal blocks. The $F_j$ preserve each data Walsh
frequency and are independent of the controls and the $P_j$.
\end{lemma}

In particular, replacing each $P_j$ by its restriction to a common
subset of controls computes the same restriction of $\widetilde T$,
including the errors. If the $P_j$ commute then $T$ and $\widetilde T$
commute, since $K(Q_j)$ is scalar at each data frequency. These are the
two properties we need to apply~\eqref{eq:correction}.

\subsection{From short sums to products}\label{sec:width}

We arrange the factors in rows. We use Lemma~\ref{lem:prod}
\emph{within} each row, and~\eqref{eq:sweep} \emph{across} the rows.
To see why, suppose we have $gr^2$ chirps. The short products lemma on
all of them would give products of $O(r\sqrt g)$ chirps. By using it
only within a row, we get products of $O(r)$ chirps and pay the factor
of $\sqrt g$ outside the cost of a sum.

\begin{lemma}[Products in rows]\label{lem:width}
Let $g\ge1$ be an integer, $r:=\ceil{\log(2g)}$ and $q:=Cr$ for a
sufficiently large absolute integer $C$. Arrange $gr^2$ involutions
diagonal in a common data basis in $g$ rows of $r^2$ each.

Suppose we can apply any sum of the form
\[
             T=\sum_{j=1}^{2^q} P_j\otimes K_j ,
\]
where the $P_j$ are weighted partial permutations on controls and each
$K_j$ is a product of at most $q$ of the given involutions. Suppose the
cost is at most $A$ on a common triangular batch of length $H$, with
errors of the form~\eqref{eq:error} in the given data basis, also under
restrictions of the controls.

Then we can apply the product on a triangular batch of the same length
$H$ at cost
\begin{equation}\label{eq:triangularcost}
                        O(\sqrt g\,(1+A)).
\end{equation}
If we can also apply these sums exactly at cost $A'$ on the same
indices, we can make the product exact at additional cost
\begin{equation}\label{eq:extracost}
                        Hr^{O(1)}(1+A+A').
\end{equation}
Besides the indices for the sums we use $O(gr^2)$ control bits.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:prod} with separate controls in each row, following
the same schedule in all rows. Consider one shear in this schedule.
Partition the control labels according to the set of rows in which the
shear is active, using only the row controls. The shear preserves this
partition.

On a part with $a>0$ active rows, we need the product of $a$
involutions, up to signs. Indeed, the shear in row $i$ is $I+M_i$. Let
$Z_i$ negate its source labels. Then $M_i^2=0$ and $Z_i M_i Z_i=-M_i$,
so $R_i:=Z_i(I+M_i)$ is an involution. Different rows use separate
controls and commute.

Take $g$ new subset bits, one per row. On this part apply
\eqref{eq:sweep} to the $R_i$, using only the $a$ active bits
and treating the rest as copies. Each $R_i$ has $2^{O(r)}$ terms using
$O(r)$ of the original involutions by Lemma~\ref{lem:prod}. Thus $U$ and
$D$ each have at most $g2^{O(r)}\le2^q$ terms, each using at most $q$ of
the involutions.

\topic{Why the correction works}
Within either sum the coefficients $P_j$ commute. Two from the same row
both insert its subset bit, or both delete it, so their product vanishes
in either order. Different rows use disjoint controls. Thus
by~\eqref{eq:error}, $T$ commutes with $\widetilde T$ on the full array,
which is where we make the correction. Each $P_j$ changes weight by one
in the same direction, so $\widetilde T$ does as well. Restricting the
$P_j$ to $I_k$ gives the restriction of this same $\widetilde T$.

\topic{Summing the costs}
If the shear touches a fraction $\rho$ of the controls in one row, then
a uniform control label gives $\E a=g\rho$. By~\eqref{eq:volume} the
calls to $\widetilde T$ and the additions on subsets have total relative
volume $O(\E\sqrt a)=O(\sqrt{g\rho})$. Parts with $a=0$ require no work.
Summing over the shears proves~\eqref{eq:triangularcost} since
$\sum\sqrt\rho=O(1)$. We use the same triangular batch throughout, so
the length stays $H$.

For an exact answer apply~\eqref{eq:correction} at each shear. The
corrections take $O(H)$ calls on the full array per shear, and there are
$r^{O(1)}$ shears. This proves~\eqref{eq:extracost}. The row controls
and subset bits together take $O(gr^2)$ bits, reused on different parts
and at different steps.
\end{proof}

\subsection{Choosing the number of rows}\label{sec:shorten}
Recall the two problems in Proposition~\ref{prop:single}. We want a
short triangular batch so we can correct the errors, and few enough
copies to fit inside one transform. We will use a second bound on sparse
matrices which gives an exact answer on a smaller batch. We prove it in
Appendix~\ref{sec:exactcube}.

\begin{lemma}[Exact computation]\label{lem:coarse}
For positive integers $t,D$ we can apply any $t$-sparse rational matrix
of order $D$ exactly at cost
\[
            (\log(2t))^{O(1)}
        \quad\text{on a batch of size }2^{t^{O(1)}+O(t\log(2D))}.
\]
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:single}]
By~\eqref{eq:chirp} it suffices to multiply $\floor{n/2}$ one-pair
chirps and possibly transform one last bit. Choose the number $g$ of
rows with $g\to\infty$ and $g(\log g)^2=o(n)$. Put
\[
 r:=\ceil{\log(2g)},\qquad q:=Cr,\qquad
 b:=\ceil{\frac{n}{2gr^2}},\qquad v:=4q^2 b .
\]
Split the pairs into $gr^2$ blocks of size at most $b$, allowing empty
blocks. Apply Lemma~\ref{lem:width} to their chirps. The smaller
transforms have width $v=\Theta(n/g)$.

The lemma asks for sums of chirps on at most $qb$ pairs each. By
Lemma~\ref{lem:shared}, given a triangular computation of $H_v$ of cost
$A_v$ and length $H$, we can take
\[
            A=O(1+A_v+S),\qquad A'=O(1+W(v)+S),
\]
where $S$ bounds the cost of exact $2^{O(q)}$-sparse calls. Besides the
batches for the sparse calls and $H_v$, we use
\begin{equation}\label{eq:reg}
                    O(gr^2+v)+2^{O(q)}
\end{equation}
extra bits. Only these and the original bits occur in the sparse maps.

Suppose we can make $S=o(\sqrt v)$. If $A_v=o(\sqrt v\,G(v))$,
then~\eqref{eq:triangularcost} gives
\[
          O(\sqrt g\,(1+A_v+S))=o(\sqrt n\,G(n))
\]
since $gv=\Theta(n)$ and $G(v)\le G(n)$. Thus any constant number of
reductions preserves the saving in the hypothesis.

\topic{Two choices of $g$}
The first row below reduces the width to a power of $\log n$, but may
use more than $n$ extra bits. The second uses $o(n)$ extra bits, but
reduces the width more slowly. We use the second row at the top of the
recursion and the first at the bottom. The last column counts all extra
bits except the batch for the smaller transform.
\begin{equation}\label{eq:twoscales}
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|c|c|c}
 g&v & \text{sparse calls} & \text{new bits}\\\hline
 \ceil{n/(\log n)^a}&\Theta((\log n)^a)&
                  \text{Lemma~\ref{lem:coarse}}& n^{O(1)}\\
 \ceil{n^\epsilon}&\Theta(n^{1-\epsilon})&
                  \text{direct addition}&O(n^{1-\epsilon})
\end{array}
\end{equation}

In the first row $q=\Theta(\log n)$ and Lemma~\ref{lem:coarse} gives
$S=q^{O(1)}$. Both the sparsity and the logarithm of the order are
polynomial in $n$ by~\eqref{eq:reg}. Thus polynomially many bits
suffice, using a single exact batch for the sparse calls.

In the second row, direct addition gives $S=g^{O(1)}$. All bits
in~\eqref{eq:reg} apart from $O(v)$ also total $g^{O(1)}$. Thus taking
$a$ large enough and $\epsilon>0$ small enough makes $S=o(\sqrt v)$ in
both rows and gives the stated bit counts. In fact, for any fixed $c$ we
can choose $a,\epsilon$ to have
\begin{equation}\label{eq:room}
                     q^c(1+S)=o(\sqrt v).
\end{equation}
We will use~\eqref{eq:room} in Section~\ref{sec:fourier}.

\topic{Reducing the length}
We choose the number of steps from the bottom up. Let $h$ be the tower
height in the hypothesis. Use the first row $h+2$ times and then the
assumed triangular computation. The bottom width is at most
$(\log^{\circ(h+2)}n)^{O(1)}$, where $\circ$ denotes iteration. Thus the
bottom batch has size at most $\log n$ for large $n$. Indeed, after
taking $h$ logarithms we need only compare a fixed power of
$\log^{\circ(h+2)}n$ to $\log^{\circ(h+1)}n$. No reduction increases the
length. Thus the length is at most $\log n$ and the total number of
extra bits is at most $n^P$ for some fixed $P$.

\topic{Reducing the number of copies}
Precede these steps by $\ell\ge1$ uses of the second row, choosing
$\ell$ so that $P(1-\epsilon)^\ell<1$. Starting with $n$ bits, we get
the following widths.
\[
 n\ \xrightarrow{\ \ell\text{ steps}\ }\
 O(n^{(1-\epsilon)^\ell})\
 \xrightarrow{\ h+2\text{ steps}\ }\
 (\log^{\circ(h+2)} n)^{O(1)} .
\]
Each of the first $\ell$ steps uses $o(n)$ extra bits. At the
intermediate width even its $P$-th power is $o(n)$, so the remaining
steps together also use $o(n)$ bits.

\topic{Removing all errors}
Use the exact option~\eqref{eq:extracost} in the outermost reduction.
Its smaller transform has length $H\le\log v$. Since $r=O(\log n)$ and
$W(v)\le\sqrt v\,G(n)$, the additional cost is at most
\[
             (\log n)^{O(1)}\sqrt v\,G(n)=o(\sqrt n\,G(n)).
\]
We have thus computed $H_n$ exactly on a batch of size $2^{o(n)}$.

Finally, split the $n$ bits into two nearly equal halves and transform
one half at a time. In each step the other half supplies at least
$2^{\floor{n/2}}$ independent inputs, enough for the exact batch just
obtained. With at most a factor of two for padding, the two costs add to
$o(\sqrt n\,G(n))$. This proves the bound for a single input.
\end{proof}

\section{Applying a sparse matrix}\label{sec:clusters}

We now prove Lemma~\ref{lem:sharp}. Our first step is to reduce to a
single family of sparse matrices. Let $A_n:=X_1+\cdots+X_n$ be the
adjacency matrix of the $n$-dimensional Boolean cube. Applying $A_n$
adds up the values at the $n$ neighbors of each vertex.

\begin{lemma}[Reduction to the cube]\label{lem:sparse}
For positive integers $t,D$, we can apply any $t$-sparse rational matrix
of order $D$ using $O(1)$ calls to $A_{t^2}$ with $O(1)$ total relative
volume and $O(1)$ additional cost per entry. We need a batch of size
$2^{O(t^2+t\log(2D))}$, in addition to any copies required by the calls
to $A_{t^2}$.
\end{lemma}

Roughly, we write the matrix as a sum of $t$ weighted permutations. We
use a first bit flip to choose a permutation and a second bit flip to
add the results. The details are in Appendix~\ref{sec:stars}. By
Section~\ref{sec:pricing} the reduction works with both exact and
triangular computations.

Here is the plan for applying $A_n$. We use $d:=2\ceil{\log(n+1)}$ bits
to specify a neighbor. For any large constant $\kappa$, we will reduce
the problem to
\begin{itemize}
\item Walsh--Hadamard transforms on $O(\kappa d^2)$ bits, and
\item a constant number of $2^{O(d/\kappa)}$-sparse matrices.
\end{itemize}
The total relative volume in each case will be bounded by an absolute
constant. Taking $\kappa$ large enough then gives a geometric decrease
in the cost. We give the construction for sufficiently large
$d\ge\kappa$.

\subsection{Specifying a neighbor by its address}

A natural attempt is to implement each bit flip as a sequence of $d$
binary choices. We would like to perform these choices in parallel, so
we would also like the operations for different choices to commute. The
following lemma gives us two lists of permutations. We can think of the
first as writing an address and the second as erasing it. Each list
commutes, and there are only $O(d)$ conflicts between the lists.

\begin{lemma}[Addresses]\label{lem:action}
For sufficiently large $n$ and $d$ as above, there are distinct
$x_1,\ldots,x_n\in\F_2^d$ and a graph $J$ on $[d]$ with $O(d)$ edges
with the following property. For any $m\ge1$ we can choose permutations
$a_i,b_i$, $i\in[d]$, of a finite set $Y$, and use the same permutations
on each of $m$ registers with index set $Y$.
\begin{enumerate}
\item The $a_i$ commute with one another, as do the $b_i$. Also
$a_i b_l=b_l a_i$ whenever $i\ne l$ and $il$ is not an edge of $J$.
\item Let $W_j$ be a product of permutations acting separately on
these registers. On one fixed register it acts by
\[
                 V_j:=\prod_i b_i^{-x_j[i]}\prod_i a_i^{x_j[i]} .
\]
On each other register it acts by any word of length at most $2d$ in the
permutations and their inverses. We can compute $A_n$ on a triangular
batch using one call to $\sum_{j=1}^n W_j$ of relative volume one and
$O(1)$ additional cost per entry.
\end{enumerate}
The batch size and $|Y|$ are elementary in $n,m$. The choice of the
fixed register and of the words may depend on other indices external to
the data and registers which do not change during the call.
\end{lemma}

The proof, in Appendix~\ref{sec:actions}, first realizes the desired bit
flips at a single starting state. We then arrange for them to work at
almost every starting state, and correct the exceptions individually.
The proof uses the exact sparse matrix bound of Lemma~\ref{lem:coarse}.

\subsection{Choosing positions in a grid}\label{sec:isolated}
A single address will use one position in each of $d$ rows. We first
describe how to find many such choices which can be recognized from
either the input or the output.

Use a $d$-by-$d$ grid of slots. A set $A$ chooses one slot in each row.
On a grid filled from an alphabet of size $a$ containing $0,1$, its move
changes every $0$ on $A$ to $1$ and leaves the other slots alone. It
requires all of $A$ to be zero. A move from one grid word to another is
\emph{isolated} if no other set permits the same source or the same
target.

\begin{lemma}\label{lem:iso}
If two independent sets $A,B$ from the same distribution on these
choices satisfy $\E a^{|A\cap B|}\le C$, some family of at most $a^d$
such sets has isolated moves on at least a $1/(16C)$ fraction of all
inputs.
\end{lemma}
\begin{proof}
Draw $\ceil{a^d/(8C)}$ sets independently. For a uniform move of one
draw, the chance of a conflict at its source with another draw, averaged
over both sets, is $\E a^{-|B\setminus A|}\le C/a^d$. The same
calculation applies with ones at the target. The other draws thus have
total conflict probability at most $2(\ceil{a^d/(8C)}-1)C/a^d\le 1/4$.
In expectation at least half the moves are isolated. Each draw has
$a^{d^2-d}$ moves, and repeated sets can be discarded.
\end{proof}

For uniform independent choices in every row the moment is
$(1+(a-1)/d)^d\le\e^{a-1}$. We need the same bound up to a constant with
a further restriction.

\topic{Grouping the sets}
For each edge of $J$, we will need one bit per pair of available slots
in its two rows. Using all $d$ slots in every row would cost $O(d^3)$
bits, whereas we want $O(d^2)$. Using only a constant number throughout
would make the overlap too large. We will restrict the slots separately
in each of several groups.

Use four letters $0,\star_0,\star_1,1$. Fix an integer $\kappa\ge2$, to
be chosen large, and take $d\ge \kappa$. Make
$R:=\ceil{\exp(4d/\kappa)}$ groups, which we call clusters. In each
cluster independently choose $\kappa$ available slots uniformly without
replacement in each row. Draw a uniform cluster and then one of its
available slots per row, independently across rows. Averaged also over
the cluster choices, two draws in different clusters agree in each row
with probability $1/d$, and in the same cluster with probability
$1/\kappa$. Thus
\[
         \E 4^{|A\cap B|}\le (1+3/d)^d+R^{-1}(1+3/\kappa)^d\le\e^3+1.
\]
Fix choices satisfying this bound and take the family $\mathcal A$ from
Lemma~\ref{lem:iso}. Assign each $A$ to one cluster $c(A)$ containing
it.

\topic{One bit per interaction}
In each cluster put a loop on each available slot, and for each edge of
$J$ connect all $\kappa^2$ pairs of available slots in its two rows.
Give the cluster its own binary word $z^c$ with one bit per edge,
including loops. Pad to even width
\[
                         p:=\kappa d+\kappa^2|E(J)|+O(1)=O(\kappa^2d).
\]
The point is that Lemma~\ref{lem:shared} will charge for only $O(p\log
R)=O(\kappa d^2)$ bits in a Walsh--Hadamard transform, even though we
use $R$ words.

Let $z$ denote all these words. For $A\in\mathcal A$, let $\delta_A$
indicate exactly the edges with both endpoints in $A$ in its assigned
cluster. A translation by $\delta_A$ changes no bit incident to a slot
outside $A$.

\subsection{Reading an address from a path}

We will make each chosen slot go from $0$ to $1$ in two steps. For
instance, in row $i$ we want the path through $\star_1$ to apply $a_i$
on the first step and $b_i^{-1}$ on the second. The path through
$\star_0$ should do nothing. Choosing the middle symbols according to
$x_j$ would then give exactly $V_j$ from Lemma~\ref{lem:action}.

\topic{Choosing the permutations}
For every $C\in\mathcal A$ and every pattern $\lambda$ on its internal
edges, including loops, take a register of Lemma~\ref{lem:action}. The
purpose of these registers is to have one where the first family writes
the address and the second family erases it. For a slot $s$ in row $i$
define a permutation $T_s(z)$ acting separately on each register
$(C,\lambda)$. Do nothing there if $s\notin C$. Otherwise compare
$z^{c(C)}$ and $\lambda$ on the internal edges of $C$ incident to $s$.
Use
\[
       \begin{cases}
          a_i & \text{if all these bits agree},\\
          b_i & \text{if all disagree},\\
          I & \text{otherwise}.
       \end{cases}
\]
The loop makes the tests disjoint. For instance, suppose $C$ consists of
two slots joined by an edge, and $\lambda=000$ on the two loops and the
edge. At $000$ both slots use the $a$'s. At $111$ both use the $b$'s.
One slot cannot use an $a$ while the other uses a $b$, since they test
the same edge. In general we use just two properties.
\begin{itemize}
\item At fixed $z$ all $T_s(z)$ commute. On a shared register, the
only possible conflict would require an edge bit to agree at one end and
disagree at the other.
\item $T_s(z+\delta_A)=T_s(z)$ for $s\notin A$, since none of the
bits it reads have changed.
\end{itemize}

\topic{Two subset sums}\label{sec:gridcalculation}
The following calculation uses just these two properties of the
permutations. We will use it again in Appendix~\ref{sec:exactcube}.

Identify $0,\star_0,\star_1,1$ with $00,01,10,11$ respectively. Let $Q$
be the subset sum matrix of Section~\ref{sec:clock} on all $2d^2$ bits
of the grid word $w$. We will apply $Q^{-1}$ and then $Q$, changing $z$
in between. The $n$ bits whose neighbors we want to sum are separate
from $w,z$ and all the registers of Lemma~\ref{lem:action}.

Let $T$ apply the product of $T_s(z)$ over slots showing $\star_1$,
leaving $w,z$ alone. This is a free permutation. Let $P_{A,j}$ require
the slots of $A$ to contain $\star_{x_j[i]}$ in row $i$, with no
condition outside $A$. This is a diagonal projection. Write
$X_{\delta_A}$ for translation of $z$ by $\delta_A$. Compute
\begin{equation}\label{eq:slotcircuit}
        (TQT^{-1})\,B\,(TQ^{-1}T^{-1}),\qquad
        B=\sum_{A\in\mathcal A}\sum_{j=1}^n P_{A,j} X_{\delta_A}.
\end{equation}

\topic{Follow a single term}
Both conjugated subset sums factor over the slots since the $T_s(z)$
commute at fixed $z$. For a term $P_{A,j}X_{\delta_A}$, each factor
outside $A$ commutes through the term by the second property above. It
cancels against its inverse.

On a slot in $A$, the two steps of a full move are
\[
        0 \ \xrightarrow{\ -T_s(z)^\nu\ }\ \star_\nu\
        \xrightarrow{\ T_s(z+\delta_A)^{-\nu}\ }\ 1,
        \qquad \nu=x_j[i].
\]
Indeed, entering $\star_1$ applies $T_s$ and leaving it applies its
inverse. The minus sign is from the single rise in $Q^{-1}$.

The test requires a star in the middle. At most one rise per slot can
precede it and one follow it. Thus the weight of $w$ increases by at
most $2d$. Equality forces the full move on $A$ with the specified stars
in between. Write $w^A$ for the result of the full move. When this move
is isolated, the block from $(w,z)$ to $(w^A,z+\delta_A)$ is therefore
\begin{equation}\label{eq:transport}
   (-1)^d\sum_{j=1}^n W_{A,z,j},\qquad
   W_{A,z,j}:=
   \prod_{s\in A}T_s(z+\delta_A)^{-x_j[i(s)]}
   \prod_{s\in A}T_s(z)^{x_j[i(s)]},
\end{equation}
where $i(s)$ is the row of $s$.

Keep only isolated sources and their matched targets, a constant
fraction by Lemma~\ref{lem:iso}. Identify each target with its source
and order by decreasing source weight. If a partial move from $w$
reaches the target matched to $w'$, then $|w'|+2d<|w|+2d$. Thus we
obtain a lower triangular matrix with the blocks in~\eqref{eq:transport}
on its diagonal.

At both ends of a matched move we know $A$ by isolation. Undo the sign
and $\delta_A$ at the output. In register $(A,\lambda)$ with $\lambda$
equal to the starting pattern on its internal edges, all tests agree
before translation and all disagree afterwards. Thus $W_{A,z,j}$ acts
there by $V_j$, and elsewhere by words of length at most $2d$.
Lemma~\ref{lem:action} now gives $A_n$ on every diagonal block. All
choices depending on $A,z$ use the physical labels of the matched edge
and run separately for each kept source, preserving the strictly
triangular errors.

If we use a triangular computation for $B$, we put its blocks first in
the order, then the decreasing source weights and finally the blocks of
Lemma~\ref{lem:action}. Thus cancellation outside $A$ is required only
on the diagonal blocks of the computation of $B$.

\subsection{The cost of the two subset sums and the middle matrix}

The matrices $Q$ and $Q^{-1}$ in~\eqref{eq:slotcircuit} are Kronecker
powers of $2\times2$ shears. By direct calculation,
\begin{equation}\label{eq:shear}
 H_1\begin{pmatrix}3&0\\0&1\end{pmatrix}
 H_1\begin{pmatrix}1&0\\0&2\end{pmatrix}
 H_1=\begin{pmatrix}8&0\\10&-6\end{pmatrix}.
\end{equation}
Scaling rows and columns gives any nonidentity lower triangular shear.
Taking Kronecker powers, we can apply either matrix using three calls to
$H_{2d^2}$ and diagonal scalings, at cost $O(dG(2d^2))$.

It remains to pay for $B$. Write $B_c$ for the part of $B$ from cluster
$c$. At fixed $w$ this is a sum of translations on $z^c=(u,v)$, so a
Walsh transform on this word diagonalizes it. We cannot afford $R$ such
transforms. The following identity will let us share them.

\topic{The sum over clusters}
Write $K_c$ for the chirp on its $p/2$ pairs and $D_c$ for
multiplication by $(-1)^{u\cdot v}$. By \eqref{eq:chirp},
$F_c=D_cK_cD_c$ is the normalized Walsh transform with its frequency
halves interchanged. Thus $F_c^2=I$ and $\Lambda_c=F_c B_c F_c$ is
diagonal, since characters are eigenvectors of translations. Put
\[
   D=\prod_c D_c,\qquad Y=\sum_c K_c,\qquad
   \Lambda=\sum_c\Lambda_c .
\]
As distinct clusters commute and $K_c^2=I$,
\[
 D B D=\sum_c K_c\Lambda_c K_c
          =\Lambda-\tfrac12[Y,[Y,\Lambda]].
\]
Indeed, $K_c$ commutes with $\Lambda_{c'}$ for $c\ne c'$, and
$[K_c,[K_c,\Lambda_c]]=2(\Lambda_c-K_c\Lambda_c K_c)$. The two diagonal
maps $D,\Lambda$ are free. For $Y$ use Lemma~\ref{lem:shared} with
\[
     q=\ceil{\log R}=O(d/\kappa),\qquad b=\ceil{p/(2q)},\qquad
     q^2 b\le q^2+qp/2=O(\kappa d^2).
\]
This uses Walsh calls of width $O(\kappa d^2)$ and a bounded number of
$2^{O(d/\kappa)}$-sparse calls, each kind at bounded total relative
volume. The constants in these bounds are independent of $\kappa$.

\subsection{Combining the bounds}
\begin{proof}[Proof of Lemma~\ref{lem:sharp}]
Start with a $t$-sparse matrix of order $D$. Put $s:=\log(2t)$ and use
Lemma~\ref{lem:sparse} with $n=t^2$, so $d\le 4s$. The construction
above costs at most
\[
                 C_\kappa s\,G(\ceil{C_\kappa s^2})
\]
apart from recursive calls. We also need a second count for
Section~\ref{sec:fourier}. If we charge just $2^j$ for each call to
$H_j$, the cost apart from the recursive calls is $O(1)$, since the WHT
calls have bounded total relative volume.

Write $\rho_i$ and $t_i$ for the relative volume and sparsity of
recursive call $i$. We have
\[
            \sum_i\rho_i\le C_0,\qquad
            s_i:=\log(2t_i)\le C_1s/\kappa
\]
for absolute $C_0,C_1$. We keep the full copy index of each call. Choose
$\kappa$ large enough that $C_1/\kappa<1$ and
$C_0\sqrt{C_1/\kappa}\le1/2$. Thus for $\alpha=1$ or $1/2$,
\[
       \sum_i \rho_i s_i^\alpha
           \le C_0(C_1/\kappa)^\alpha s^\alpha\le s^\alpha/2 .
\]
For bounded $d$ we use direct addition. Summing the geometric series for
$\alpha=1$ proves the lemma since $G$ is nondecreasing. With the second
count, $\alpha=1/2$ gives cost $O(\sqrt s)$ per entry.

It remains to check the batch size. For a cube of dimension $n$, the
number of extra indices is elementary in $n$ alone. Indeed, there are at
most $4^d$ sets and $2^{O(d)}$ patterns per set, and all the registers
in Lemmas~\ref{lem:action} and~\ref{lem:shared} have elementary size.
The order $D$ only affects the copies in the reduction to the cube. In
particular, the next cube has dimension $(t')^2$ regardless of the order
of the sparse matrix. For a call with different matrices on fixed slices
we take their direct sum. This preserves sparsity, and the order before
adding copies is bounded by the size of the cube construction at its
parent. With bounded branching and depth $O(\log(2s))$, we need only a
product of elementary sizes of uniformly bounded height. This is
elementary in $t,D$, as desired.
\end{proof}

\section{Reducing finite abelian Fourier transforms to the WHT}\label{sec:fourier}

We now prove~\eqref{eq:reduction}. In this section and
Appendices~\ref{sec:wide} and~\ref{sec:abelshare} we count each circuit
in two ways. Its \emph{cost} charges $2^j\sqrt j$ for a call to $H_j$.
Its \emph{overhead} charges just $2^j$. Both counts charge one for each
ordinary gate. We want cost $O(N\sqrt{\log N})$ and overhead
$o(N\sqrt{\log N})$ in total.

For instance, a parallel layer of $H_j$'s on a fraction $\rho$ of the
entries contributes $\rho\sqrt j$ to the cost per entry and $\rho$ to
the overhead per entry. If an input to a WHT call requires scaling, we
can use one ordinary gate for it, at most doubling both counts.

We will use the WHT directly and also to apply sparse matrices. With
this convention we can take $G(n)=1$ in the proof of
Lemma~\ref{lem:sharp}, giving cost $O(\log(2t))$ per entry for a
$t$-sparse matrix on a triangular batch. The overhead is
$O(\sqrt{\log(2t)})$ by the end of Section~\ref{sec:clusters}. This also
works for complex matrices since their entries are used only in the
diagonal $W$ of~\eqref{eq:stars}. The same observation applies to
Lemma~\ref{lem:coarse}.

\subsection{Two steps in the proof}

First we use a constant number of rounds to get cyclic groups whose
orders are small powers of two. Then we apply many of the resulting
transforms at once. This is where we will need the WHT and the sparse
matrix bound.

\topic{From an abelian group to cyclic orders}
Let $m$ be the least common multiple of the orders of the elements of a
finite abelian group. There is an element $g$ of order $m$. Indeed each
maximal prime power dividing $m$ is the order of a multiple of some
element, and the sum of elements of pairwise coprime orders has order
their product. The character $g\mapsto\omega_m$ on $\langle g\rangle$
extends to the whole group. To enlarge a subgroup by $x$, let $t$ be
least positive with $tx$ in the subgroup and assign $x$ any $t$th root
of the value at $tx$. This respects all relations since every multiple
of $x$ in the subgroup is a multiple of $tx$. The resulting character
takes values among the $m$th roots of unity. Since it maps $\langle
g\rangle$ bijectively onto these roots, each element is uniquely a sum
of an element of $\langle g\rangle$ and an element of the kernel.
Induction on the kernel gives the cyclic factors. Characters on a
product are products of characters, so the Fourier matrix is the
Kronecker product of the cyclic Fourier matrices, up to permutations.

For instance, $\Z/12\Z$ is the product of $\Z/3\Z$ and $\Z/4\Z$, so
$F_{12}$ equals $F_3\otimes F_4$ up to permutations. We also want to
reduce $F_r$ to small transforms when $r$ is prime. For this we allow a
constant number of rounds. Write $\log^{\circ h}$ for $h$ iterations of
the logarithm.

\begin{lemma}\label{lem:smooth}
Fix $h\ge1$. For all sufficiently large $N$, a Kronecker product of
Fourier matrices of total order $N$ can be computed on $2N$ entries in
$O_h(1)$ rounds, allowing permutations and diagonal scalings. Each round
acts on disjoint sets of entries by Kronecker products of Fourier
matrices whose individual orders are powers of two at most $\log^{\circ
h}N$.
\end{lemma}

\begin{prop}\label{prop:smallorders}
There is a fixed integer $j$ such that for all sufficiently large $n$
the following holds. For any product of cyclic groups of total order
$2^n$, each of order a power of two at most $\log^{\circ j}n$, the
Fourier transform has a complex linear circuit of cost $O(\sqrt n)$ per
entry on one input, with overhead $o(\sqrt n)$ per entry.
\end{prop}

The key point in Proposition~\ref{prop:smallorders} is that the constant
in the cost is independent of the largest cyclic order. For instance, if
every order equals $M$, the radix-two FFT~\cite{CT} uses one parallel
layer of $H_{n/\log M}$'s in each of $\log M$ steps. This costs
$\sqrt{n\log M}$ per entry.

\begin{fourierrestatement}
\fourierclaim
\end{fourierrestatement}
\begin{proof}
Put $n:=\log N$ and take $j$ from Proposition~\ref{prop:smallorders}. By
the cyclic decomposition, we can apply Lemma~\ref{lem:smooth} with
$h=j+3$. In each round, on any set of $D$ entries with $\log D\ge
n^{1/3}$, the individual orders are at most
\[
           \log^{\circ h}N\le\log^{\circ j}(\log D)
\]
for sufficiently large $N$. Hence Proposition~\ref{prop:smallorders}
gives cost $O(\sqrt{\log D})=O(\sqrt n)$ per entry, with overhead
$o(\sqrt n)$. On a smaller set apply the factors one at a time by direct
addition. There are at most $n^{1/3}$ nontrivial factors, each of order
$\log^{\circ h}N$ or less, hence $o(n^{1/6})$. This takes only $o(\sqrt
n)$ gates per entry.

Summing over the bounded number of rounds proves the reduction. By
Theorem~\ref{thm:main}, we can implement every WHT call using at most a
constant times its assigned cost. This proves the theorem.
\end{proof}

\subsection{Reducing the cyclic orders}\label{sec:smooth}

We adapt the reduction of OpenAI~\cite[Sections~6 and~8]{Fourier} using
Good's factorization~\cite{Good} and Bluestein's convolution~\cite{Blu}.
The issue is the space used by each reduction. Even doubling the space
on each of $k$ factors would cost us a factor of $2^k$.

\begin{proof}[Proof of Lemma~\ref{lem:smooth}]
Omit factors of order one and put $B_r=I_2\otimes F_r$. We first explain
how to get the two copies needed by each factor. For a list of orders
$r_1,\ldots,r_e$ with product $m$, split the list into two groups of
sizes differing by at most one and apply one group at a time. If the current group has $k$
factors, the other gives $M\ge 2^{k-1}$ independent vectors. Round $M$
up to a multiple of $2^k$, at most $2M$. After a permutation we can now
use a tensor product of $B_r$'s, one for each factor of the group. The
additional vectors transform separately. Thus we have implemented
$F_{r_1}\otimes\cdots\otimes F_{r_e}$ on the first $m$ entries of an
invertible block diagonal map on $2m$ entries, in two steps.

\topic{A short length with small factors}
For $r\ge2$ take $m=\binom{2j}j$ largest with $m\le r/2$, allowing
$j=0$. Successive terms grow by a factor less than four, so $r/8<m\le
r/2$. Write $m=\prod p_i$ for its maximal prime powers. Each is at most
$2j\le 2\log r$. Indeed $m\ge2^j$, and for any prime $p$ its exponent in
$m$ is
\[
 \sum_{\ell\ge1}\big(\floor{2j/p^\ell}-2\floor{j/p^\ell}\big),
\]
whose terms are zero or one and vanish for $p^\ell>2j$. By the Chinese
remainder theorem $F_m$ equals $\bigotimes_i F_{p_i}$ up to
permutations. Index row $a$ by the residues $a\bmod p_i$, and column $b$
by the unique tuple with $b=\sum_i b_i m/p_i\bmod m$. By the first
paragraph, $F_m$ thus extends to an invertible block diagonal map on $r$
entries using two steps on smaller $B_{p_i}$'s. For $m=1$ use the
identity.

\topic{Replacing $B_r$}
We first add $F_r X$ to $Z$ without any unused entries. Since
$2ab=a^2+b^2-(a-b)^2$, up to diagonal scalings we need only add $TX$ for
$T[a,b]=\omega_{2r}^{-(a-b)^2}$. Split both rows and columns into
consecutive intervals of length at most $d:=\ceil{m/2}$. Since $r<8m$, a
$16$ by $16$ grid suffices.

For instance, when $r=13$ we have $m=6$ and $d=3$. For a block
starting at $(a_0,b_0)$, put $t_i:=\omega_{26}^{-(a_0-b_0+i)^2}$.
A full block and the vector we use to compute it are
\[
 \begin{pmatrix} t_0&t_{-1}&t_{-2}\\t_1&t_0&t_{-1}\\t_2&t_1&t_0\end{pmatrix},
 \qquad v=(t_0,t_1,t_2,0,t_{-2},t_{-1})^\tr .
\]
The block is in the upper left of the circulant with first column
$v$. We can apply this circulant using $F_6$, hence $F_2$ and $F_3$.

In general, each block has at most $2d-1\le m$ diagonals and is constant
on each. Thus it is the leading block of an $m$ by $m$ circulant
$C[i,j]=v[(i-j)\bmod m]$. Indeed the differences $i-j$ in the block are
distinct modulo $m$ for distinct diagonals, so we can assign the
corresponding entries of $v$ and set the rest to zero.

Write $A:=C\oplus 0$ on $r$ entries. To add $AX$ to $Z$, apply the
extension of $F_m$ to both vectors, add via $\diag(F_m v)\oplus0$, and
undo both changes. This works since $F_m C=\diag(F_m v)F_m$ by
transforming each column. The diagonal additions take three parallel
rounds of $F_2$'s up to scalings and permutations by~\eqref{eq:shear}.
By summing a geometric series, $F_s^2$ is $s$ times the permutation
$i\mapsto-i$. Hence $F_s^{-1}$ is a scaled row permutation of $F_s$.

Permute the desired input and output intervals to the front. Let $P,Q$
project onto the output and input intervals, respectively, and set
$D:=2P-I$, $D':=2Q-I$. Four additions with sign changes and scaling
suffice since
\[
               \tfrac14(A+DA+AD'+DAD')=PAQ .
\]
Thus we can add via just this block, restoring all other entries. Adding
over the blocks gives the desired operation. Finally three such
additions give $B_r$, since
\[
 \begin{pmatrix}I&F_r\\0&I\end{pmatrix}
 \begin{pmatrix}I&0\\-F_r^{-1}&I\end{pmatrix}
 \begin{pmatrix}I&F_r\\0&I\end{pmatrix}
 =\begin{pmatrix}0&F_r\\-F_r^{-1}&0\end{pmatrix},
\]
and $-F_r^{-1}$ differs from $F_r$ only by scaling and permutation.

\topic{Iteration}
Start with the two groups on $2N$ entries. In each step replace all
$B_r$'s simultaneously by the bounded number of steps just proved,
inserting identities as needed. Tensor products distribute over direct
sums, so each new step still acts on disjoint sets by products of
$B_p$'s and $F_2$'s, up to permutations and scalings. If the previous
maximum order was $u\ge2$, the new one is at most $2\log u$, counting
each $B_p$ by $p$. After $h+1$ replacements this is
$O_h(\log^{\circ(h+1)}N)\le\log^{\circ h}N$ for large $N$. Use one last
replacement of every $B_r$, this time taking $m$ to be the largest power
of two at most $r/2$. We still have $r/8<m\le r/2$, and now extend $F_m$
by the identity on the remaining entries. This leaves only the claimed
orders.
\end{proof}

\subsection{Fourier transforms with small cyclic factors}\label{sec:abelianclosure}

Let $N=2^n$ be the total order and let $M$ be the largest of the cyclic
orders, all powers of two. We refer to $\log |G|$ as the
\emph{width} of a group $G$.
We use the reduction of Section~\ref{sec:closure}. Two details need
care. A phase of order greater than two is no longer an involution.
Also, different cell transforms in the sharing lemma may have different
triangular batches.

\topic{Pairing and signs}
Pair the factors of each order $m$. At most one of each order remains.
Doing these separately by direct addition costs $O(M^2)$ per entry.

On a pair of order $m$, let $K_m$ be the multiplier $\omega_m^{\xi\eta}$
in the Fourier basis of the two indices. The sum over $\eta$ in the
inverse transform gives
\[
 K_m[(u,v),(u',v')]=m^{-1}\omega_m^{-(u-u')(v-v')}.
\]
Expanding the exponent shows that $K_m$ and $F_m\otimes F_m$ differ only
by diagonal scalings and an exchange of the indices. These Fourier bases
are used for the identity only.

Let $K$ be the product of the multipliers on any block of pairs. Reflect
the second index of every pair by $v\mapsto-v$ and call this permutation
$J$. Then $JKJ=K^{-1}$. On one extra bit set
\[
 W=\begin{pmatrix}0&K^{-1}\\ K&0\end{pmatrix},
 \qquad D_0=\diag(I,J),\qquad X=\begin{pmatrix}0&I\\ I&0\end{pmatrix}.
\]
Thus $W^2=I$ and
\begin{equation}\label{eq:signswitch}
                   D_0 X W D_0=I_2\otimes K .
\end{equation}
Use separate bits on disjoint blocks. Apply all the input permutations
$D_0$ before computing the product of the $W$'s, and all the output
permutations $D_0X$ afterwards. In particular, the reflections never
occur inside the sums we have to correct.

\topic{Two initial bounds}
We use the following lemma, proved in Appendix~\ref{sec:wide}. For the
Walsh--Hadamard transform we had to save an arbitrarily large constant
in the cost of a triangular batch. Now that we have proved
Theorem~\ref{thm:main}, a constant factor suffices.

\begin{lemma}\label{lem:wide}
Let $b\ge1$ be an integer. A Kronecker product of at most $b^2$ complex
involutions on $b$ bits each has a triangular computation of elementary
batch size in $b$ at cost $O(b^{3/2})$ per entry, with overhead
$O(b^{3/4})$ per entry.
\end{lemma}

Suppose $M\le\log n$. Put $b:=2\ceil{n^{1/3}}$. Fill blocks with pairs
until adding the next pair would give width greater than $b-1$. Since
each pair has width at most $2\log M$, every block except possibly the
last has width at least $b/2$ for large $n$. Thus there are at most
$1+2n/b\le b^2$ blocks. Use one more bit per block
for~\eqref{eq:signswitch} and add copy bits to bring each width up to
$b$.

By Lemma~\ref{lem:wide}, we have a triangular computation of elementary
batch size in $n$ at cost $O(b^{3/2})=O(\sqrt n)$. The overhead is
$O(b^{3/4}+M^2)=o(\sqrt n)$ per entry, including the unpaired factors.

On one input we also have an exact circuit of cost $O(\sqrt{n\log M})$.
The radix-two FFT~\cite{CT} uses $\log m$ steps for $F_m$, each applying
$H_1$ on one bit up to permutations and diagonal scalings. Indeed, first
transform the even and odd entries separately by $F_{m/2}$. At each
$0\le j<m/2$, scale the second result by $\omega_m^j$, then add and
subtract to get outputs $j$ and $j+m/2$. Synchronize the steps over all
factors, padding with identities. Step $i$ applies $H_{s_i}$ on $s_i$
bits, one per active factor. This gives $2^{n-s_i}$ transforms in
parallel. Each bit participates in one step, so $\sum_i s_i=n$.
Cauchy--Schwarz bounds the cost by $\sum_i\sqrt{s_i}\le\sqrt{n\log M}$.

\subsection{Sharing smaller Fourier transforms}\label{sec:abelianstep}

We need a version of Lemma~\ref{lem:shared} for phases other than signs.
On $G=\prod_i\Z/m_i\Z$ put $\chi(x,y)=\prod_i\omega_{m_i}^{x_i y_i}$. A
list $x$ in $G$ is a homomorphism from the group of data frequencies to
$G$. Each entry selects a data frequency of matching order or an integer
multiple of one, with zero for padding. A \emph{phase} acts in the data
Fourier basis by the multiplier $\chi(x,y)$ for two such lists.
Appendix~\ref{sec:abelshare} proves the following lemma.

\begin{lemma}\label{lem:abelshare}
Let $q$ be sufficiently large and $M$ a power of two with $2\le M\le q$.
Put $\ell:=\log M$ and $L:=M^{20}$. Let $G$ be a product of cyclic
groups of orders dividing $M$, each occurring a multiple of $L$ times.
Write $b:=\log|G|$. For $R\le2^q$, let $K_j$ be products of $q$ phases
on lists in $G$, and $P_j$ weighted partial permutations on controls. To
compute
\[
                         T:=\sum_{j=1}^R P_j\otimes K_j
\]
the following suffice.
\begin{itemize}
\item We use $q^{O(1)}$ layers of Fourier transforms on extra indices.
The widths $w$ satisfy $4q^2b/L\le w\le 4q^2b$ and $\sum\sqrt w=O(q\sqrt
b)$, counting every layer with multiplicity. We need at most $\ell$
different groups, all using the same cyclic orders as $G$.
\item We use $q^{O(1)}$ calls to $2^{O(q)}$-sparse matrices,
$q^{O(1)}$ additional cost and $O(q^2 b)+2^{O(q)}$ extra bits.
\end{itemize}
The groups depend only on $G,M,q$. All extra indices are restored. Using
one triangular computation per group, with separate copy indices for
different groups, gives~\eqref{eq:error}, now preserving each data
Fourier frequency.
\end{lemma}

\topic{The rows and blocks}

As in Section~\ref{sec:shorten}, choose the number of rows $g$ and put
\[
 r:=\ceil{\log(2g)},\qquad q:=C_0r,\qquad B:=gr^2,\qquad
 b_0:=\ceil{\frac{n}{2B}} .
\]
We take $C_0$ a sufficiently large absolute integer. Use $\ell:=\log M$
and $L:=M^{20}$ from Lemma~\ref{lem:abelshare}. We will have
$g\to\infty$, $g(\log g)^2=o(n)$, $M\le\sqrt q$ and $LM\log M\le b_0$.

If there are $a_m$ pairs of order $m$, distribute them as evenly as
possible among $B$ blocks, separately for each $m$. Every block then
fits in the same list of cyclic orders, that of the group
\[
 G=\prod_{\substack{m\mid M\\m>1}} (\mathbb Z/m\mathbb Z)^{u_m},
 \qquad u_m=L\ceil{\frac{a_m}{BL}},\qquad b=\log|G|.
\]
Unused places specify zero frequencies in the sharing lemma. No extra
entries are needed in the original data. We have
\[
 \frac{n-M\log M}{2B}\le b\le\frac n{2B}+LM\log M .
\]
Thus $b=\Theta(b_0)$ and $v:=4q^2 b=\Theta(n/g)$.

We apply the proof of Lemma~\ref{lem:width} to the $W$'s from
\eqref{eq:signswitch}, one for each block. There is one change.
Each $W$ is a sum of two terms, one for each value of its extra bit.
Each term is a partial permutation on the bit times $\chi(x,y)$ or
$\chi(-x,y)$ on the data, for lists in $G$.

Thus expanding a product of $O(r)$ such $W$'s still gives only
$2^{O(r)}$ terms. Include their extra bits in the controls when applying
Lemma~\ref{lem:abelshare}. The commutation argument is unchanged since
different rows use disjoint bits, and two terms from the same row still
give zero in either order. We obtain the required sums with errors of
the form~\eqref{eq:error}.

\begin{proof}[Proof of Proposition~\ref{prop:smallorders}]
We check that the two reductions in~\eqref{eq:twoscales} still work. By
Lemma~\ref{lem:abelshare} there are at most $\ell$ different groups of
cells, all with cyclic orders at most $M$ and widths $v/L\le w\le v$.
Use one triangular batch per group, also for its inverse, which differs
by a permutation and scaling. Their lengths add as an upper bound by
Section~\ref{sec:pricing}.

\topic{Cost}
Suppose each smaller transform has cost $O(\sqrt w)$ and overhead
$o(\sqrt w)$ per entry, uniformly over the groups. By the sharing lemma,
the layers for each sum have $\sum\sqrt w=O(\sqrt v)$. All other work
for this sum costs $q^{O(1)}(1+S)$, where $S$ is the cost of an exact
sparse call. Choose $a,\epsilon$ so that this is $o(\sqrt v)$
by~\eqref{eq:room}. Thus the sum has cost $O(\sqrt v)$ and overhead
$o(\sqrt v)$. As in~\eqref{eq:triangularcost}, the product costs
$O(\sqrt{gv})=O(\sqrt n)$ and has overhead $o(\sqrt n)$, as desired.

The extra bits still satisfy~\eqref{eq:reg}, including the $gr^2$
private bits in~\eqref{eq:signswitch}. As before, the sparse maps use
only these extra bits and the data. We may take $a$ large enough that
the first row has $b_0=\Theta(q^{a-2})\ge q^{12}$. The same lower bound
holds in the second row. Thus whenever $M\le\sqrt q$, we have $L\le
q^{10}$, $LM\log M\le b_0$ and $w\ge(\log n)^2$.

\topic{The batches}
Use the first row $h+2$ times, where $h$ is the tower height of the
initial triangular computation. As in Section~\ref{sec:shorten}, each
bottom batch has size at most $\log n$. There are at most $\ell\le\log
q$ children per node and constantly many levels. Thus the lengths sum to
$(\log n)^{O(1)}$ and the extra bits to at most $n^P$ for some fixed
$P$. Precede this by $t\ge1$ uses of the second row with
$P(1-\epsilon)^t<1$. Even summing over all $(\log n)^{O(1)}$ nodes gives
$o(n)$ extra bits.

It suffices to assume $M\le\log^{\circ(h+5)}n$. Indeed, the first $t$
reductions keep every width above a fixed power of $n$, and each
subsequent reduction keeps it above the square of the previous
logarithm. Thus $M\le\sqrt q$ throughout, and $M$ is at most the
logarithm of each bottom width.

In the outermost reduction the length $H$ is polylogarithmic. The exact
radix-two algorithm gives $A'=O(\sqrt{v\log M})$.
Thus~\eqref{eq:extracost} makes the answer exact at additional cost
$(\log n)^{O(1)}\sqrt v=o(\sqrt n)$.

Finally, split the given cyclic factors into two groups whose widths
differ by at most $2\log M$, by stopping near half the total width. With
$j=h+6$, the bound on $M$ just used holds for both groups. Transform
them in turn. The other group supplies $2^{n/2-O(\log M)}$ independent
inputs, enough for the exact batch of size $2^{o(n)}$. Padding the last
batch costs at most a constant factor, proving the proposition.
\end{proof}

\clearpage
\appendix

\section{Computing a product using short products}\label{sec:product}

We prove Lemma~\ref{lem:prod} by adapting the graphs of
Ye~\cite[Construction~15.7 and Lemma~15.11]{Ye}. We write $V:=\prod_i
V_i$ as a sum over paths, and cut the paths at a small set of vertices.
Between cuts, a path will have only $O(\sqrt k)$ steps. Thus we can
specify it with $O(\sqrt k)$ bits and it uses only $O(\sqrt k)$ of the
$V_i$.

\topic{One bit}
We use the following form of Whitehead's identity, as in
Ye~\cite[Lemma~15.2]{Ye} (see also Weibel~\cite[Chapter~I,
Exercise~1.11]{Weibel}). For an involution $W$ put
\[
       N(W):=\begin{pmatrix}-I&0\\-W&I\end{pmatrix},
       \qquad F:=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\]
Direct multiplication gives $N(W)^2=I$ and $(FN(W))^3=I_2\otimes W$.
Thus for commuting involutions $W_i$ we can apply $\prod_i W_i$ by
repeating the following three times. Perform the list of instructions
$N_i(W_i)$ on separate control bits $i$, then complement all these bits.
Indeed, operations on distinct bits commute. This restores the controls.

We can represent $N_i(W)$ by a graph with two paths from its entry to
its exit, according to the identity
\[
                  N_i(W)=-Z_i-E_i^+ W .
\]
One edge goes straight to the exit with sign $-Z_i$. The other applies
$-E_i^+$ and then $W$. If $W$ is a product, we can replace it by its
graph on this second path. Thus a path which skips the product takes
just one step, however long the product is. A complement of any number
of bits is one permutation edge.

\topic{Grouping the instructions}
Pad the $V_i$ with identities to the least $v_0=32\cdot64^s\ge k$,
$s\ge0$. Use $v_j:=v_0/64^j$ bits on level $j=0,\ldots,s$. Start with
the three lists for the $V_i$ on level zero.

Each list again consists of commuting involutions. To perform a list of
length $v_j>32$, we treat its halves in turn. Group each half into
$v_{j+1}$ blocks of 32 consecutive instructions. Apply the rule above to
their block products, reusing the level-$(j+1)$ bits for the second
half. Thus one list calls six lists of length $v_j/64$. We chose 32 so
that $6\sqrt{v_j/64}<\sqrt{v_j}$.

At length 32, perform the instructions directly. Each rise calls its
block of 32 instructions one level lower, also performed directly, or
applies a data factor $V_i$ at level zero. For instance, when $s=1$, a
list of 2048 instructions calls six lists of 32. Each rise in one of the
six executes a block of 32 of the original instructions.

This gives three trees of calls, one per repetition. At depth $r<s$ each
call has six children one level higher. From depth $s$ on, a direct call
has up to 32 children one level lower. Thus a call at depth $r$ uses
level $\min(r,2s-r)$.

Give each call distinct positions, including an entry and an exit before
any subsequent complement. Add global start and end positions. The
resulting acyclic graph has polynomially many positions, bounded degree
in both directions, and $n:=2^{\sum_j v_j}$ control labels per position.
Each edge sends a label to at most one label, with a sign and possibly a
data factor. Multiplying along each path and adding over paths gives
$I_n\otimes V$, although an individual path may change its control
label.

\question{Which bits can rise}
Fix one of the $3\cdot6^j$ lists at depth $j\le s$. During this list all
complements act on higher levels. Hence a bit at level $j$ can only stay
fixed or rise. We track these bits down the tree, stopping at the direct
calls on level $j$. Give the root of this subtree the set $T$ of all
$v_j$ bits.
\begin{itemize}
\item When a list calls six lists, give the first three the first
half of $T$ and the last three the second half.
\item When a direct call opens a block, give the child the
corresponding one of 32 equal parts of $T$.
\end{itemize}
Indeed, each grouping combines equally many old instructions. Hence at
distance $\ell$ from this root only bits in the assigned set $T$ can
rise on level $j$, and $|T|\le v_j/2^\ell$. Repeating this for every
list gives each call at depth $r$ at most $r+1$ sets, at most one per
level.

\question{Where should we cut}
At either endpoint of a call at depth $r$, give a label the smallest
positive integer \emph{height} $h$ such that for every assigned set $T$,
\[
           \left|\wt_T-|T|/2\right|\le32(r+1)\sqrt{h|T|},
\]
where $\wt_T$ counts ones in $T$. Use height one elsewhere. We will cut
at heights greater than one. We keep $h$ general for
Appendix~\ref{sec:wide}.

Write $p_x(h)$ for the fraction of labels at position $x$ with height
greater than $h$. For a uniform label and $m=|T|$,
$\E\e^{t(\wt_T-m/2)}=\cosh(t/2)^m\le\e^{mt^2/8}$ by the power series.
Markov's inequality with $t=\pm4u/\sqrt m$ bounds the probability of a
deviation greater than $u\sqrt m$ by $2\e^{-2u^2}$. Thus
\begin{equation}\label{eq:prodheight}
   p_x(h)\le 2(r+1)\e^{-2\cdot32^2(r+1)^2h},
   \qquad \sum_x p_x(h)^{1/3}=O(2^{-h}),
\end{equation}
since there are at most $6\cdot32^r$ endpoints at depth $r$.

\topic{Distance between cuts}
Consider a path segment with all internal heights at most $h$. In our
fixed list at depth $j$, a call $\ell$ generations down which lies
strictly inside the segment has at most
\[
                64(j+\ell+1)\sqrt{h v_j/2^\ell}
\]
rises on level $j$. Indeed, their number is the increase in $\wt_T$, and
we just bounded its deviation at both ends.

Take the maximal such calls on the path. There are $O(1)$ at each depth.
Apart from the root, their parents must contain a segment endpoint, and
each parent has at most 32 children. At most two direct calls on level
$j$ touch the endpoints, with 32 instructions each. Summing over $\ell$
gives $O((j+1)\sqrt{h v_j})$ rises in this list.

Each call takes $O(1)$ steps besides its children, since even a direct
call has only 32 instructions. There are $O(6^s)$ calls through depth
$s$. Every deeper call we enter uses one of the rises just counted,
apart from at most $s$ calls in progress at the start of the segment.
Thus the segment has length
\begin{equation}\label{eq:prodlength}
 O\left(1+s+\sum_{j=0}^s 6^j(j+1)\sqrt{h v_j}\right)
                  =O(\sqrt{hk}),
\end{equation}
since $\sqrt{v_j}=\sqrt{v_0}/8^j$ and $6<8$.

\topic{From paths to shears}
Mark all labels of height greater than one and all labels at the global
endpoints. If $p_x$ denotes the marked fraction at $x$, then $\sum_x
p_x^{1/3}=O(1)$ by~\eqref{eq:prodheight}. Keep the marked labels at each
position as a register. The
\emph{transfer} between two registers is the sum of all paths
between them with no internal mark.

By~\eqref{eq:prodlength} a starting position, branch choices and
stopping time take $O(\sqrt k)$ bits. They fix the positions and the
product of $O(\sqrt k)$ data factors. Repeats cancel in pairs. A rise is
injective on the labels where it is allowed, and a complement is a
permutation. Hence each choice gives a weighted partial permutation even
after imposing the marking conditions. Thus there are only $2^{O(\sqrt
k)}$ terms in all.

Assign each transfer to the endpoint with larger $p_x$, breaking ties
arbitrarily. In topological order at $x$, add the assigned incoming
transfers in one shear, then the assigned outgoing ones in another. Thus
each source is finalized before use. Each shear at $x$ touches at most
\[
 n\left(p_x+\sum_{y:p_y\le p_x}p_y\right)
          \le n p_x^{2/3}\left(1+\sum_y p_y^{1/3}\right)
\]
labels. Thus $\sqrt\rho=O(p_x^{1/3})$, giving the desired sum.

\topic{Restoring arbitrary inputs}
Write $X,Y$ for the initial and final registers and $Z$ for all
registers other than $X$, including $Y$. Our shears give a map
$R(X,Z)=(X,TZ+LX)$. Cutting each path at its marks shows that the $Y$
part of $LX$ is $(I_n\otimes V)X$.

Omitting all transfers from $X$ gives $R_0(X,Z)=(X,TZ)$. To add $LX$ to
arbitrary contents $Z$, compute
\[
 (X,Z)\ \xrightarrow{R_0^{-1}}\ (X,T^{-1}Z)\
        \xrightarrow{R}\ (X,Z+LX).
\]
Now undo both operations, skipping all updates to $Y$. Since no step
reads $Y$, this restores everything else, leaving just $Y\gets
Y+(I_n\otimes V)X$.

Negating $X$ first gives $N(I_n\otimes V)$. Repeating this operation
followed by a swap three times applies $V$ on both registers. All
registers fit in $O(1)$ blocks of $n$ labels, rounded up to a power of
two, hence in $O(k)$ bits. Use each pair of blocks in turn as $X,Y$.
Inverting a shear negates its terms, and omissions only restrict them.
Thus all bounds are preserved.

\section{Sorting diagonal entries in an unknown basis}\label{sec:sorting}

We prove Lemma~\ref{lem:cutoff}. We first show how to specify a circuit
on a triangular batch just by giving linear equations.

\subsection{Sparse linear systems}\label{sec:cycle}
We use a version of the time expansion of
OpenAI~\cite[Lemma~3.3]{Fourier}. The shift in the next lemma also
appears in Appendix~\ref{sec:actions}.

\begin{lemma}\label{lem:cycle}
Let $L$ divide $k$. There is a rational matrix $U$ with characteristic
polynomial $(x-1)^k$ which differs from the forward cyclic shift on
$[k]$ in at most $L$ rows and $k/L$ columns.
\end{lemma}

For instance, for $k=4$ our matrices for $L=4$ and $L=2$ are
\[
  \begin{pmatrix}
   0&0&0&-1\\ 1&0&0&4\\0&1&0&-6\\0&0&1&4
  \end{pmatrix}
  \qquad\text{and}\qquad
  \begin{pmatrix}
   0&-6&0&-1\\ 1&4&0&4\\0&1&0&0\\0&0&1&0
  \end{pmatrix}.
\]
The first changes only the last column. The second changes only the
entries in the first two rows of the even columns.

\begin{proof}
Keep the path $1\to2\to\cdots\to k$. Replace $k\to1$ by the following
edges, one for each $r\in[k]$,
\[
 b\to b+1-r,\qquad b:=L\ceil{r/L},\qquad
 \text{with weight } c_r:=(-1)^{r+1}\binom kr .
\]
Each new edge goes from a multiple of $L$ to $[L]$ and gives a cycle of
length $r$ through $L$. These are the only simple cycles, since one must
visit $L$ between any two new edges. Thus a term of $\det(I-tU)$ uses at
most one cycle. The cycle of length $r$ contributes
$(-1)^{r-1}(-t)^rc_r=-t^rc_r$, so $\det(I-tU)=1-\sum_r c_rt^r=(1-t)^k$.
\end{proof}

\begin{lemma}\label{lem:system}
Consider a homogeneous linear system over $\Q$ in inputs, outputs and
auxiliary variables, with equally many inputs and outputs. Suppose it
has $s\ge1$ nonzero coefficients, has a solution for every input and
determines the output uniquely. There is a triangular computation of
this map with at most $s$ copies and $O(s)$ gates per copy.
\end{lemma}
\begin{proof}
Keep a basis of the auxiliary columns, setting all other auxiliary
variables to zero. The output columns are independent modulo their span,
by uniqueness on zero input. Keeping independent rows thus leaves an
invertible $k\times k$ system $Ru=X$ with $k\le s$. Forming $X$ takes
$O(s)$ gates.

Put $P:=I-R$ and take $U$ from Lemma~\ref{lem:cycle} with $L=k$. On $k$
copies we solve $(I-U\otimes P)u=X$. The characteristic polynomial of
$U$ splits over $\Q$, so we may triangularize $U$ in a rational basis.
In this basis the system is block triangular with $R$ on the diagonal.
Its inverse has diagonal blocks $R^{-1}$. In the original basis the
system reads
\[
 u_i=X_i+P u_{i-1}+c_{k+1-i}P u_k\quad(1\le i\le k),\qquad u_0=0.
\]
Run the recurrence without its last term, obtaining $v_k$ at the end.
The omitted terms contribute $\sum_r c_r P^r u_k=(I-R^k)u_k$ to $u_k$.
Hence $u_k=R^{-k}v_k$. Apply this dense matrix to just one vector, then
run the full recurrence with $u_k$ known. Both passes together take
$O(k^2+ks)=O(ks)$ gates.
\end{proof}

\subsection{Interpolation}\label{sec:interpolation}

We would like the property of polynomial interpolation that any $n$ of
$2n$ values determine the rest. We will also need to specify the
relation using only $O(n)$ nonzero coefficients.

\begin{lemma}\label{lem:interpolation}
For every $n\ge1$ there is a rational $n\times n$ matrix $A$ such that
assigning arbitrary values to any $n$ of the $2n$ entries of $(w,Aw)$
determines the rest uniquely. This relation is given by a linear system
with $O(n)$ nonzero coefficients.
\end{lemma}
\begin{proof}
Take $4n$ equations in the $2n$ entries and $3n$ auxiliary variables. We
want a perfect matching between equations and remaining variables after
deleting any $n$ of the $2n$ entries.

Let each variable choose $c$ random equations and each equation choose
$c$ random auxiliary variables, independently with replacement. With
positive probability every set of $j\le2n$ vertices on either side
chooses at least $j$ neighbors in all. Indeed, for a sufficiently large
constant $c$ the probability of failure is at most
\[
  2\sum_{j=1}^{2n}\binom{5n}j\binom{4n}j
         (j/(3n))^{cj}
  \le 2\sum_{j\ge1}\big(3\e^2(2/3)^{c-2}\big)^j<1 .
\]
Here $\binom ab\le(\e a/b)^b$ follows from $(1+b/a)^a\le\e^b$.

Each allowed deletion leaves the chosen neighbors of every surviving
vertex in place. Thus every set of size at most $2n$ still has at least
as many neighbors. For a set of size $j>2n$, a failure would give
$4n-j+1$ vertices on the other side with at most $4n-j$ neighbors. Hence
there is a perfect matching. Indeed, from an unmatched variable in a
maximum matching, follow unmatched edges forward and matched edges back.
All reached equations must be matched, or reversing a path increases the
matching. Thus the reached variables outnumber their neighbors, a
contradiction.

Number the distinct edges, giving edge $i$ coefficient $2^{2^i}$. Each
remaining determinant has a term for every perfect matching, with
absolute values distinct powers of two. The largest exceeds the sum of
the others. Thus all these systems are invertible. Taking the first $n$
entries to be $w$ defines $A$.
\end{proof}

\subsection{Two orders of the copies}

\begin{proof}[Proof of Lemma~\ref{lem:cutoff}]
Use $n$ copies indexed by times $t\in[n]$. For every $i,t\in[n]$ impose
$x_{i,t}=y_{i,t}+z_{i,t}$, where $x_{i,t}$ is the input vector in slot
$i$ at time $t$. Our output will be $y_{i,t}$. For $s=1-n,\ldots,n-1$
form the two lists
\[
 Y^s=(y_{1,s+1},\ldots,y_{n,s+n}),\qquad
 Z^s=(z_{1,s+n},\ldots,z_{n,s+1}).
\]
Set $y=z=0$ at times $t\le0$ and leave times $t>n$ free of input
constraints. For $T:=\bigoplus_i T_i$ and $A$ from
Lemma~\ref{lem:interpolation}, impose
\[
                  T A Y^s=A Y^s,\qquad T A Z^s=0.
\]
Here $A$ acts on slots, applying the same scalar equations in each of
the $D$ coordinates. Thus the relations among vectors hold in any basis.

For instance, let $n=2$ and take $A=H_1$. At a common basis coordinate
where the entries of $T_1,T_2$ are $0,1$, the equations give
$y_{2,s+2}=-y_{1,s+1}$ and $z_{1,s+2}=z_{2,s+1}$. Thus
\[
          (y_{1,t},y_{2,t})=(x_{1,t},0)+(-z_{2,t-1},-y_{1,t-1}).
\]
The diagonal entries are now in the order $1,0$, up to errors from
earlier times.

In general, fix a coordinate where $r$ of the $T_i$ have entry one. Then
$n-r$ entries of $AY^s$ and $r$ entries of $AZ^s$ are forced to zero. By
interpolation the first $r$ entries of $Y^s$ determine the rest, and the
last $n-r$ entries of $Z^s$ determine the rest. In both cases the
determining values occur strictly earlier in time. Thus for slot $i\le
r$ we know $z_{i,t}$ from earlier times and set
$y_{i,t}=x_{i,t}-z_{i,t}$. For $i>r$ we already know $y_{i,t}$ and set
$z_{i,t}=x_{i,t}-y_{i,t}$. This is consistent, since dependent entries
at nonpositive times see only zeros and free entries after time $n$ can
be arbitrary. Hence $x\mapsto y$ is triangular in time with the required
diagonal.

For each $s$ the equations have $O(nD)$ nonzeros, using the sparse
relations for $A$ and keeping the wires of the circuits for $T$ as
variables. Apply Lemma~\ref{lem:system} with its copy order first and
time second. The $O(n^2D)$ nonzeros for $n$ times give cost $O(1)$ per
entry, as desired.
\end{proof}

\section{Sparse matrices and the Boolean cube}\label{sec:coarse}
We reduce sparse matrices to cube adjacency. For the exact bound we will
also use the grid of Section~\ref{sec:clusters}, with a different choice
of permutations.

\subsection{A reduction to cube adjacency}\label{sec:stars}

\begin{proof}[Proof of Lemma~\ref{lem:sparse}]
Write $Be_j=\sum_{p=1}^t b_{pj}e_{\pi_p(j)}$ for permutations $\pi_p$ of
$[D]$. Indeed, view the nonzeros of $B$ as edges from inputs to outputs.
We can add zero-weight edges, allowing repetitions, to make every degree
$t$. Counting edges shows that each input set has at least as many
neighbors. Thus we can remove a perfect matching by the argument in
Appendix~\ref{sec:interpolation}, and repeat.

\topic{Choosing a summand with a bit flip}
We want a path from $(0,j)$ to $(*,\pi_p(j))$ through $(p,j)$, where we
can multiply by $b_{pj}$. We will choose $p$ by flipping bit $p$ of a
$t$-bit word $w$, then flip it back to sum the results.

Let $Q$ be the least power of two exceeding $t$. Use symbols
$s\in\{0,\ldots,2Q-1\}$. View them as bit strings with bitwise addition
$\oplus$, and write $*:=Q$. On $(s,j,w)$ let $A$ sum the moves
\[
                (s,j,w)\mapsto(s\oplus p,j,w+e_p),\qquad p\in[t].
\]
Replacing $s$ by the invariant $s\oplus\bigoplus_{p:w_p=1}p$ gives
independent copies of $A_t$ on $w$. For the return trip let $P$ swap $0$
and $*$ and apply $\pi_p$ to $j$ at symbol $p$. Put $R:=P^{-1}AP$, and
let $W$ be diagonal with entry $b_{pj}$ at $(p,j,w)$ for $p\in[t]$, zero
elsewhere. Thus the part of $RWA$ from $0$ to $*$ gives $B$ on $j$ since
its paths are precisely
\[
 (0,j,w)\xrightarrow{A}(p,j,w+e_p)
         \xrightarrow{R}(*,\pi_p(j),w).
\]

\topic{Keeping a constant fraction of the inputs}
So far we have used only the fraction $1/(2Q)$ with $s=0$. Take $t$
copies of $(s,j,w)$, called sites. Let $A,R,W$ now denote the respective
sums over sites. Thus $A$ gives copies of $A_{t^2}$ and $R$ is a
conjugate of $A$. To force all three operations to use the same site,
compute
\begin{equation}\label{eq:stars}
                [R,[W,A]]=RWA-RAW-WAR+AWR .
\end{equation}
Indeed, operations on different sites commute, so this is the sum of the
individual double commutators. On one site from $0$ to $*$, only $RWA$
contributes. The weight is zero at both ends, and starting with $R$
would take $0$ to a symbol $Q\oplus p$ of weight zero.

Keep inputs with exactly one $0$ and no $*$, and outputs with exactly
one $*$ and no $0$. Only the site marked by the $0$ can change, so we
get independent copies of $B$. We kept a fraction
$\frac{t}{2Q}(1-1/Q)^{t-1}=\Omega(1)$ of the $2^{t^2}(2QD)^t$ entries.
The bounds follow by Section~\ref{sec:pricing}.
\end{proof}

\subsection{An exact bound for sparse matrices}\label{sec:exactcube}

\begin{proof}[Proof of Lemma~\ref{lem:coarse}]
By Lemma~\ref{lem:sparse} it suffices to apply $A_n$ exactly at cost
$d^{O(1)}$, using $n^{O(1)}$ extra bits, where $d:=2\ceil{\log(n+1)}$.
We may assume that $d$ is sufficiently large. Use the grid of
Section~\ref{sec:isolated} and any $n$ distinct nonzero $d$-bit
addresses. We use only the calculation with two subset sums, with new
permutations in place of Lemma~\ref{lem:action}.

Choose slots uniformly in the $d$ rows, with no clusters. We may also
require $|A\cap C|<d/2$ for distinct choices. Indeed, in the proof of
Lemma~\ref{lem:iso} the chance of some pair agreeing in at least $d/2$
rows is at most $4^{2d}2^d d^{-d/2}=o(1)$. Since the isolated fraction
is at most one, discarding these outcomes lowers its expectation by only
$o(1)$.

Among the isolated sources, keep a most frequent weight and only the
corresponding targets. After cancelling the factors outside $A$, every
retained path in~\eqref{eq:slotcircuit} must raise the weight by $2d$.
Thus we get~\eqref{eq:transport} exactly, with a positive sign since $d$
is even. There are at most $2d^2+1$ weights. Thus we can afford to
repeat $O(d^2)$ times, computing each subset sum directly. It remains to
give the translations and commuting permutations in these two equations.

\topic{Distinguishing the chosen set}
Give every pair $e$ of slots, allowing loops, one integer coordinate
$z_{e,t}$ for every slot $t$. This time $\delta_A[e,t]$ is one if
$e\subseteq A$ and $t\in A$, and zero otherwise. For $i,j\in C$ define
the color of their pair in $C$ by
\[
     r_{ij}:=\floor{\frac2d\sum_{t\in C}z_{\{i,j\},t}}\pmod 4.
\]
When $A=C$, every color in $C$ increases by two. Otherwise each
increases by at most one, since $|A\cap C|<d/2$. Only for $C=A$ do
colors move to their opposites. The colors at slots outside $A$ stay
fixed.

There are $K=O(d^6)$ coordinates. Start each at an integer in $[0,K-1]$
and use ordinary integer addition. Thus at the output we also allow $K$,
increasing the volume by $(1+1/K)^K\le\e$. In~\eqref{eq:slotcircuit} use
the first conjugated subset sum on the input box and the second on the
output box. For each translation, the permutations outside $A$ are
unchanged, so their factors still cancel. On a matched move undo the
translation to restore $z$.

For fixed grid letters the middle matrix adds some of the translations
by $\delta_A$. Reading $z$ as an exponent vector, this just multiplies a
polynomial by a fixed sum of monomials. Pad the input by zeros on the
larger box, evaluate on a grid of $K+1$ distinct rational points per
variable, multiply and interpolate. This works since the product has
degree at most $K$ in each variable. Each change of basis uses a matrix
of order $K+1$ on one variable at a time, at cost $O(K^2)$ per entry.

\topic{A register for each $C$}
Write $p_i:=(r_{ij})_{j\in C}$ and let $\bar p_i$ add two to every
color. Take a bit $u_{i,p}$ for each $i\in C$ and $p\in(\Z/4\Z)^C$, and
a bit $y_S$ for each nonempty $S\subseteq C$. We want two bits
$u_{i,p},u_{j,q}$ to occur together in a monomial only if $p[j]=q[i]$.
For nonempty $S$ put
\[
       F_S(u):=\sum_{(q_i)_{i\in S}}\prod_{i\in S}u_{i,q_i}
                        \qquad\text{over }\F_2,
\]
summing over choices with $q_i[j]=q_j[i]$ for all $i,j\in S$ and
$q_a[a]\in\{0,1\}$ for the first slot $a$ of $S$. This last test will
choose between two opposite colors.

Let $L_{i,p}$ flip $u_{i,p}$, let $D$ add $F(u)$ to $y$, and set
$J_{i,p}:=D L_{i,p} D$. The $L$'s commute among themselves, as do the
$J$'s. Also $L_{i,p}$ commutes with $J_{j,q}$ if $i=j$ or $p[j]\ne
q[i]$. Indeed, $J_{j,q}$ adds to $y$ the change in $F$ when we flip
$u_{j,q}$. Under either condition this change is independent of
$u_{i,p}$.

Let $T_i(z)$ act on this register by $L_{i,p_i}J_{i,\bar p_i}$ for $i\in
C$, and by the identity otherwise. At fixed $z$ all these factors
commute since the two ends of every pair see opposite colors in the $L$
and $J$ factors. Also $T_i$ is unchanged when we add $\delta_A$ with
$i\notin A$. Thus the cancellation giving~\eqref{eq:transport} applies.

\topic{Reading the bit flips}
Fix an isolated move $A$ and its starting $z$, both known at the two
ends after undoing $\delta_A$. In a register $C\ne A$ the $L$'s and
$J$'s at both ends still commute, since no color in $C$ changes by two.
Hence the actions $Q_x$ on all such registers for the different
addresses $x$ are commuting involutions.

In register $A$ the two lists $p_i,\bar p_i$ exchange. Write $h:=\sum_i
x_i e_{i,\bar p_i}$ and $l:=\sum_i x_i e_{i,p_i}$, indexing $x$ by the
slots of $A$ in row order. The first step adds $F(u)+F(u+h)$ to $y$ and
$h+l$ to $u$. The second restores $u$ and adds $F(u+h+l)+F(u+h)$ to $y$.
The net change in $y$ is
\[
                        b(x):=F(u)+F(u+h+l).
\]
These vectors form a basis as $x$ ranges over all nonzero strings.
Indeed, write $x_T:=\prod_{i\in T} x_i$. Each coordinate has the form
\[
          b_S(x)=x_S+\sum_{\varnothing\ne T\subsetneq S}c_{S,T}x_T .
\]
There is no constant term. To get $x_S$ the lists must be all $p_i$ or
all $\bar p_i$ by agreement on each pair, and the test at $a$ keeps
exactly one choice. Thus the evaluation matrix is a unit triangular
matrix times the transpose of the subset sum matrix on nonempty subsets,
so is invertible.

For each fixed $A,z,u$, express the bit string $y$ in this basis. This
amounts to permuting array indices. In the new coordinates, adding
$b(x)$ flips bit $x$. Conjugate by the permutation applying $\prod_x
Q_x^{y_x}$ to the other registers. Flipping bit $x$ changes this product
by $Q_x$, cancelling that summand's action on the other registers. Thus
we get $A_n$ on the $n$ bits indexed by our chosen addresses. All
remaining bits index independent copies. The registers and coordinates
use $O(4^d(d4^d+2^d)+K\log K)=n^{O(1)}$ bits. The cost is
$O(d^2(K^2+d^2))=O(d^{14})$ per entry, as desired.
\end{proof}

\section{Encoding the bit flips}\label{sec:actions}

We prove Lemma~\ref{lem:action}. To flip bit $j$ we would like to write
its $d$-bit address $x_j$ in a blank register, look up $j$ and erase
$x_j$. We first make most of the writing and erasing operations commute.
We then allow the register to start at any value and show how to restore
it on a triangular batch.

\subsection{Writing and erasing an address}

\topic{Doing the lookup as we erase}
Suppose the register is in state $z$, which includes a word $w$. Use
moves $A_i$ to write bits of $w$ and moves $B_i$ to erase them. Take a
function $F$ of the state with values in $\F_2^n$. Each time we apply
$B_i$, also add $F(z)+F(B_i z)$ to an $n$-bit label $u$. These changes
telescope. Thus we just need $F$ to be $e_j$ after writing $x_j$ and
zero at the blank state.

This preserves commutations among the $B_i$. For commuting moves
$A_i,B_r$ we also need the change in $u$ to be the same whether we apply
$A_i$ before or after $B_r$. In other words, we want
\begin{equation}\label{eq:square}
          F(z)+F(A_i z)+F(B_r z)+F(A_iB_r z)=0.
\end{equation}
We will use two words of check bits to make this hold for all but $O(d)$
pairs $i,r$.

\topic{The addresses}
When the checks pass, we will give the same answer near each address.
The checks will fail at the boundary of this neighborhood. Put
$\ell:=d/2=\ceil{\log(n+1)}$, $\delta:=10^{-4}$ and $h:=\floor{\delta
d/10}$. We use an $\ell$-by-$d$ binary matrix $H$ with at most sixteen
ones per row, such that
\begin{equation}\label{eq:code}
                  |Hv|\ge 2|v|\qquad (|v|\le\delta d).
\end{equation}
Choose distinct nonzero $x_1,\ldots,x_n$ in $\ker H$. This is possible
since $|\ker H|\ge 2^\ell\ge n+1$. By~\eqref{eq:code} these addresses
and zero have pairwise distances greater than $\delta d$.

To obtain $H$, match eight copies of each column uniformly to sixteen
copies of each row, counting incidences modulo two. For $1\le j\le\delta
d$, the probability that some $j$ columns meet at most $5j$ rows is at
most
\[
 \binom dj\binom{\ell}{5j}(5j/\ell)^{8j}
            \le [10^6(j/d)^2]^j\le 100^{-j}.
\]
Indeed, after each match into the chosen rows the fraction of their
remaining copies can only decrease. These bounds sum to less than one.
If $8j$ incidences meet more than $5j$ rows, more than $2j$ rows are hit
exactly once. This gives~\eqref{eq:code}.

\topic{Keeping one check word small}
Use states $z=(s,t,w)$ with $s,t\in\F_2^\ell$, $w\in\F_2^d$ and
$s+t=Hw$. Writing will change $s$, and erasing will change $t$. We want
at least one of $s,t$ to have weight at most $h$ at all times. Testing
the weights directly could make every writing move depend on every
erasing move. We use a graph to make the tests local.

Between two copies of $[\ell]$ take $Cd$ independent uniform edges. For
a large enough constant $C$, with positive probability every two sets of
size greater than $h$ are joined, since $4^\ell(1-(h/\ell)^2)^{Cd}<1$.
Write $s\sim t$ if their supports are joined. Keep only states with
$s\not\sim t$, so that one of the two words is small. Writing $H_i$ for
column $i$ of $H$, perform each move if its test passes and do nothing
otherwise.
\[
\begin{array}{ccl}
 \text{move}&\text{test}&\text{new state}\\[2pt]
 A_i & H_i\not\sim t & (s+H_i,t,w+e_i)\\
 B_i & s\not\sim H_i & (s,t+H_i,w+e_i)
\end{array}
\]
The tests preserve $s\not\sim t$, and each move preserves $s+t=Hw$. Each
family consists of commuting involutions since no move changes any test
in its family. Also $A_i$ and $B_r$ commute if $H_i\not\sim H_r$, since
neither changes the other's test. Join $i\ne r$ in $J$ if $H_i\sim H_r$
or $H_r\sim H_i$. Each sampled edge gives at most $16^2$ edges of $J$ by
the row weight bound.

\topic{Checking the square}
Set $F(z):=e_j$ if $|s|,|t|\le h$ and $|w+x_j|<2h$, and zero otherwise.
The distance bound ensures uniqueness of $j$. On a square
in~\eqref{eq:square} with $H_i\not\sim H_r$, mark the corners passing
both weight tests $|s|,|t|\le h$. The first test depends only on the
$A_i$ move and the second only on the $B_r$ move. They cannot both vary,
since then some corner would fail both. Thus we mark no corners, the
ends of one edge, or the whole square.

Along a marked edge $w$ changes by at most one bit. It cannot reach
distance exactly $2h$ from $x_j$ at a marked corner, since then
\[
                4h\le |H(w+x_j)|=|s+t|\le2h
\]
by~\eqref{eq:code}. Hence $F$ is constant on the marked corners,
proving~\eqref{eq:square}.

Extend the moves to $(z,u)$ as above, with $A_i$ leaving $u$ alone.
Write $A_x,B_x$ for the products of the extended moves of each type over
$i$ with $x[i]=1$. Set $L_j:=B_{x_j}A_{x_j}$. Starting from $z=0$, the
states follow
\[
             (0,0,0)\longrightarrow(0,0,x_j)
                            \longrightarrow(0,0,0)
\]
since $Hx_j=0$. Every test passes because $t=0$ throughout the first
half and $s=0$ throughout the second. By telescoping, the change in $u$
is $F(0,0,x_j)+F(0,0,0)=e_j$. Thus $L_j$ and its inverse both send
$(0,u)$ to $(0,u+e_j)$.

\subsection{Simulating one move by one increment}\label{sec:prefix}

\topic{Starting anywhere}
Let $\Gamma$ be the group generated by the extended moves. Every
$f\in\Gamma$ commutes with translations of $u$, since the moves do. Let
$\phi(f)$ be the $u$ part of $f(0,0)$. Then
\[
                  \phi(fL_j^{-1})=\phi(f)+e_j
\]
since $fL_j^{-1}(0,0)=f(0,e_j)$. Thus we can start with \emph{any} $f$
if we can multiply it on the right by $L_j^{-1}$. To make the motion
easy to undo, we will represent $f$ by a long product and simulate a
move by changing just one exponent.

Put $N:=|\Gamma|\le (2^{2\ell+d+n})!$ and $p:=2dn^2N$. For an even $k$
to be chosen later, take $Y:=(\Gamma\times\Z/k\Z)^p$. A register has
fixed labels $g_1,\ldots,g_p\in\Gamma$ and moving coordinates
$y_1,\ldots,y_p$ modulo $k$. It represents $f_p$, where
\[
                  f_0:=I,\qquad f_r:=g_r^{y_r\bmod 2}f_{r-1}.
\]

For an extended move $S$ increase $y_r$ by one at the first position
where
\[
                   g_r=f_{r-1}S f_{r-1}^{-1}.
\]
Do nothing if there is no such position. Use these permutations for
$a_i,b_i$. Their inverses decrease the same coordinate, since the test
at $r$ uses only earlier moving coordinates. At a hit $g_r^2=I$ since
$S^2=I$. Either step toggles the parity of $y_r$ since $k$ is even. It
thus replaces $f_r$ by $g_r f_r=f_r S$, and hence $f_i$ by $f_i S$ for
every $i\ge r$.

If $S$ and $T$ commute, all tests for $T$ stay the same, since $(f_i
S)T(f_i S)^{-1}=f_i T f_i^{-1}$. The two increments therefore commute,
even when a test misses. This proves the first part of
Lemma~\ref{lem:action}.

\topic{Reading the answer}
In the distinguished register $V_j$ applies the $a_i$ with $x_j[i]=1$,
then the corresponding $b_i^{-1}$. Each successful step multiplies on
the right by an involution. Thus if all steps hit, they give
\[
                f_p\longmapsto f_p A_{x_j} B_{x_j}=f_p L_j^{-1}.
\]
On a separate $n$-bit data word $v$, apply $v\mapsto v+\phi(f_p)$ both
before and after the call to $\sum_j W_j$. In summand $j$ this gives
$v\mapsto v+e_j$.

For a uniform register label, conditional on earlier positions, exactly
one of the $N$ choices of $g_r$ hits. The probability of missing all $p$
positions is at most $(1-1/N)^p\le\e^{-2dn^2}$. Each step preserves the
uniform distribution since it is a permutation. Thus $V_j$ misses some
step on at most a $2d\e^{-2dn^2}\le1/n$ fraction of labels. For each
such input subtract the wrong contribution and add the correct one with
the same register outputs. Summed over $j$ this costs at most two gates
per entry on average.

\subsection{Removing the increments}\label{sec:strip}

Concatenate the $M:=mp$ moving coordinates of all registers. Each step
changes a coordinate by $0$ or $\pm1$ depending only on earlier
coordinates and fixed labels. Thus each word changes each coordinate by
at most $2d$ in either direction. Add $2d$ to every output coordinate,
one permutation common to all summands. Now for fixed $j$ the summand
flips data bit $j$ and maps
\[
               y_i\longmapsto y_i+c_i(y_1,\ldots,y_{i-1}),
                       \qquad 0\le c_i\le4d.
\]
Here $c_i$ may depend on $j$ and all fixed labels.

\topic{One coordinate}
Take $k:=L^2$ for an even $L$. We would like to replace powers of the
cyclic shift $S$ on $[k]$ by powers of $U$ from Lemma~\ref{lem:cycle}.
In a common rational basis all $U^c$ are triangular with ones on the
diagonal. The correction $U^c-S^c$ has at most $cL$ nonzero columns,
since the powers agree wherever $c$ forward steps miss the $L$ changed
columns. Applying the same argument to the transposes bounds the number
of nonzero rows by $cL$ as well.

\topic{Many coordinates}
Later shifts may depend on earlier coordinates. To see which corrections
to make, write the register permutation as
\[
                I+\sum_{i=1}^M (P_i-P_{i-1}),
\]
where $P_i$ performs just the first $i$ shifts and $P_0=I$. For a prefix
$r=(y_1,\ldots,y_{i-1})$, let $r'$ be its image under those first $i-1$
shifts. Then
\[
        P_i-P_{i-1}=\sum_r e_{r'}e_r^\tr
                          \otimes (S^{c_i(r)}-I)\otimes I_{>i}.
\]
Add $U^{c_i(r)}-S^{c_i(r)}$ to the middle factor to get $U^{c_i(r)}-I$.
Each such correction uses the original inputs, with the same prefix map
$r\mapsto r'$ and flip of data bit $j$.

Order the coordinates from $M$ down to $1$, in the basis for $U$ on
each. In each corrected difference the factors after $i$ are identities
and the factor at $i$ is strictly triangular. Hence the whole difference
is strictly triangular, regardless of the matrix on the prefix. Only the
initial $I$ remains on the diagonal, giving $X_j$ on the data, as
desired.

\topic{Cost}
Take the least even $L\ge(2+n+M+d)^8$. For fixed $j,i$, the prefixes are
permuted bijectively. Thus the corrections for distinct prefixes use
disjoint inputs and disjoint outputs. Pad each to order $a:=4dL$ on its
affected rows and columns. They use at most an $a/k$ fraction of the
entries. By Lemma~\ref{lem:coarse} the total cost per entry over all
$j,i$, including addition, is at most
\[
            O\left(nM\,\frac{4d}{L}(\log(2a))^C\right)=O(1)
\]
for an absolute $C$. Use one extra batch as large as the largest needed
for any correction, padding by Section~\ref{sec:pricing}. Its size and
$|Y|^m=(Nk)^M$ are elementary in $n,m$. This proves
Lemma~\ref{lem:action}.\qed\par

\section{Sharing changes of basis}\label{sec:chirps}

We prove Lemma~\ref{lem:shared}. We adapt the calculation of Walsh block
sums in Kartal~\cite[\textit{PencilData.lean},
\textit{balance}]{Kar10}. We first explain the
polynomial identity underlying the algorithm. We then show how to
compute its terms. Appendix~\ref{sec:abelshare} will use the same
identity with different parameters.

\subsection{A majority polynomial}\label{sec:majority}

Each summand in Lemma~\ref{lem:shared} uses a product $K$ of $q$ signs
$k_t$. Indeed, split its pairs into $q$ lists of at most $b$ pairs each
and pad with zeros. At a fixed Walsh frequency, each list contributes
one sign to $K$.

For each sign $k$ we will construct a matrix $C=k(I-E)$. We can share
the changes of basis needed to apply the $C$'s. The matrix $E$ factors
through a small fraction of the values of an auxiliary index, so we call
its use an \emph{erasure}. If we simply multiply the $q$ matrices, some
terms in the expansion have only one erasure. We need many erasures in
every term except $KI$, so that we can give the remaining terms disjoint
sets of labels and compute them together.

For instance, the majority of three signs is $f(x,y,z)=(x+y+z-xyz)/2$.
Thus $f(k,k,k)=k$, and even replacing one copy of $k$ by an arbitrary
value still gives $k$. Hence substituting $k(I-E_1),k(I-E_2),k(I-E_3)$
gives $kI$ plus terms with at least two erasures. We need an analogous
identity for products. We give a polynomial description of the walk in
Kartal~\cite[\textit{Hinge.lean}, \textit{Walk.tree}]{Kar10}.

\begin{lemma}\label{lem:majority}
Let $q\ge 1$, $e\ge0$ and $h\ge q+2e$ be integers. There is a
multilinear polynomial $f$ over $\Q$ in an $h$ by $q$ array of
variables, with at most $4^h$ monomials. Each monomial uses at most one
entry per row and an odd number per column. Moreover,
\begin{equation}\label{eq:maj}
             f(1-z)=1+\sum_{|v|>e} c_v\prod_{(s,t)\in v}z_{s,t},
\end{equation}
with at most $8^h$ terms and each $v$ using each row at most once.
\end{lemma}
\begin{proof}
For an array $x$ of signs with $h$ rows and $q$ columns, let $M_r$ be
the sign of the sum of the first $r$ entries in column one, with ties
giving zero. We look at the \emph{changes} in this majority. For
instance, if the column starts with $-,+,+,+$, the first four changes
are $-1,1,1,0$.

Define $f(x)=1$ if there are no columns. Otherwise put
\[
           f(x):=\sum_{r=1}^h (M_r-M_{r-1}) f(x_{>r,>1}),
\]
where we delete the first $r$ rows and the first column in the recursive
call. For one column this sum telescopes to $M_h$. For two columns we
get
\[
  f(x)=\sum_{r=1}^h (M_r-M_{r-1})
              \operatorname{sgn}\!\left(\sum_{s>r} x_{s,2}\right).
\]
Thus each change in the first majority starts a new majority on the
remaining rows.\footnote{To compare with Kartal's walk, let $e$ be the
current column sum. A $+1$ changes the majority by one exactly at
$e=-1,0$, and a $-1$ changes it by minus one exactly at $e=0,1$. For the
two possible continuations $U,V$, the constant and linear coefficients
in the next sign are $(U+V)/2$ and $(U-V)/2$. These are the two
transitions in \textit{Walk.tree} for the coefficients of $f$, reading
the columns in reverse order.}

We claim that $f(x)=1$ whenever at most $e$ rows have any negative
entries and $h\ge q+2e$. We induct on $q$. Suppose the first $r$ rows
contain $e'$ such rows. If $r>2e'+1$, both majorities are positive, so
the term vanishes. Otherwise at least $q-1+2(e-e')$ rows remain and the
recursive call gives one. Thus the whole sum again telescopes to
$M_h=1$.

Write each majority as a multilinear polynomial by interpolating in one
sign at a time. Each monomial uses an odd number of entries of the
column, since reversing all signs negates the majority. Thus each
monomial of $f$ uses an odd number of entries per column and at most one
per row. There are at most $4^h$ monomials. We can specify one by
marking the last row used for each recursive step, and then marking the
rows that occur in the monomial.

Fixing all but $e$ rows to $+1$ gives the constant polynomial one by
multilinearity. Thus in $f(1-z)$ all nonconstant terms supported on at
most $e$ rows cancel. Since each original monomial expands into at most
$2^h$ terms, this gives~\eqref{eq:maj}.
\end{proof}

\subsection{Erasing part of a digit}\label{sec:erase}

\topic{Lists of frequencies}
For now the group of one list is $G=\F_2^b$, and the sign associated to
two lists $x,y$ is $k=\chi(x,y):=(-1)^{x\cdot y}$. The same construction
works over $\mathbb C$ with
\[
 G=\prod_i\Z/m_i\Z,\quad \chi(x,y)=\prod_i\omega_{m_i}^{x_i y_i},
 \quad \omega_m:=\exp(-2\pi\mathrm i/m).
\]
Write $F_G=(\chi(x,y))_{x,y\in G}$ for the Fourier matrix. Thus
$F_{\F_2^b}=H_b$. A list is a fixed homomorphism from the group of data
frequencies to $G$. We will just select coordinates of matching orders,
pad with zeros and take integer multiples. In particular, at any fixed
$u$, the multiplier $\chi(x,u)$ is a character of the data frequency.
This is simply a translation of the original data. We use the data
frequencies only in the analysis.

\topic{The construction}
Let $P$ be the permutation matrix of a three-cycle. For a large constant
$a$ to be chosen later put
\[
                 M:=(I-P)^{\otimes a},\qquad p:=3^a .
\]
The $p$ by $p$ matrix $M$ has diagonal one and rank $2^a$, and
$M_{uv}M_{vu}=0$ if $u\ne v$. Thus there is a skew-symmetric integer
matrix $A$ with $A_{uv}=1$ whenever $u\ne v$ and $M_{uv}\ne0$.

Use one index in $[p]$, which we call a \emph{digit}, and $p$ cells
$z_1,\ldots,z_p\in G$. For $k=\chi(x,y)$ and a column $c$ equal to $\pm
e_u$ or $e_v-e_u$ for $u\ne v$, set
\[
         D_c e_z:=\chi(x,c^\tr A z)\,e_{z+cy},
                     \qquad T_u:=D_{e_u}.
\]
Here $e_u$ is a unit vector. Since $c^\tr A c=0$, the phase is unchanged
by the translation. We have $D_c^{-1}=D_{-c}$ and
\begin{equation}\label{eq:pair}
             T_u^{-1}T_v=k^{-A_{uv}}D_{e_v-e_u}
                         \qquad(u\ne v).
\end{equation}
Indeed, the translation by $e_v y$ changes the phase in $T_u^{-1}$ by
$k^{-A_{uv}}$.

Write $M=UV$ with rational $U,V$ and inner dimension $2^a$. Let
\[
 F:=V\diag(T_v),\qquad F':=\diag(T_u^{-1})U,\qquad
 E:=F'F,\qquad C:=k(I-E),
\]
where $U,V$ act on the digit alone. Thus $F$ erases part of the digit,
reducing its number of possible values from $p$ to $2^a=\eta p$, where
$\eta:=(2/3)^a$. By \eqref{eq:pair}, $C$ has zero diagonal blocks, and
for $u\ne v$ its $(u,v)$ block is $-M_{uv}D_{e_v-e_u}$. Thus no factor
$k$ occurs explicitly in $C$, $F$ or $F'$. When we know which $k$ to
compute we also have, for any fixed $u\ne v$ with $M_{uv}\ne0$,
\begin{equation}\label{eq:triple}
                      T_u D_{e_v-e_u}T_v^{-1}=k I .
\end{equation}

\topic{Common changes of basis}
For fixed $c$, write $z=z_0+ct$ with $t\in G$, requiring $z_0$ to vanish
at a chosen coordinate with $c_i=\pm1$. This is a permutation of the
indices. The map $D_c$ adds $y$ to $t$ and leaves $z_0$ fixed. Applying
$F_G$ on $t$ turns $D_c$ into the multiplier
\[
                    \chi(x,c^\tr A z_0)\chi(\widehat t,y)
\]
at frequency $\widehat t$. For fixed cell indices this is a translation
of the data. The inverse change costs one more $F_G$. Indeed,
$F_G^{-1}=|G|^{-1}J F_G$ with $J$ negating the index, by summing a
geometric series on each cyclic factor.

\subsection{Computing many products at once}\label{sec:abelrows}

We want to add $2^{O(h)}$ products, each with $h$ slots. We can use a
different list of frequencies in each slot of each product. A term may
also include a scalar and a weighted partial permutation of the
controls. We first assign the slots to rows of cells, and then give two
ways to compute such sums.

\topic{Markers}
Use $h^2$ rows in $h$ groups of $h$. Give each row one digit, $p$ cells
and one marker bit. A choice $B$ of one row per group assigns slot $s$
to the row $b_B(s)$ chosen from group $s$. Thus for fixed $B$ different
slots use disjoint rows and commute at each data frequency. On row $r$
let $R_r$ be the marker rise and put $R_B:=\prod_{r\in B}R_r$. For
independent uniform choices, $\E 2^{|B\cap B'|}=(1+1/h)^h\le\e$. By
Lemma~\ref{lem:iso}, we can use at most $2^h$ choices for which $\sum_B
R_B$ contains a permutation submatrix of relative size at least
$1/(16\e)$.

In both calculations multiply each term by $R_B$ and sum also over $B$.
We will combine the results to obtain our desired map times $\sum_B
R_B$. Only then do we isolate and undo the permutation. At most
$\ceil{16\e}$ repetitions restore all the markers.

\topic{Summing commuting products}
We use the signed flips from Kartal~\cite[\textit{JointRate.lean},
\textit{JordanWigner}]{Kar10}. If every $U_i$ commutes with every $V_j$,
put $\gamma_i=(\prod_{j<i} Z_j)X_i$ on fresh bits, one per summand.
These square to identity and anticommute at distinct indices, since one
flip crosses one sign. Writing $U=\sum_i\gamma_i U_i$, $V=\sum_i\gamma_i
V_i$ gives
\[
                \sum_i U_iV_i=\tfrac12(UV+VU).
\]
Repeat this split for products with a fixed number of factors whenever
factors from different positions commute. Put all inherited signed
permutations on the first factor of their subproduct and use fresh bits
at the next split. Thus each split still has the required commutations,
and only a bounded number of sums of single factors times signed
permutations are needed.

\topic{First calculation}
We can sum products of $C$'s on separate slots. Expand each $C$ over its
digit pairs. An unused slot contributes just its marker rise, leaving
the digit and cells alone. This gives at most $p^{2h}$ terms per
product. Group the factors $R_rD_c$ by direction $c$, with one more
group for bare rises and one for all control and digit maps. Factors
from different groups commute. On different rows the cell operations
commute at each frequency, and on the same row both orders vanish by
$R_r^2=0$.

There are only a constant number of groups since $p$ is constant. Thus
the anticommutator calculation reduces the problem to a bounded number
of sums of individual groups, each with signed permutations. For the
group of direction $c$ do its common change on all $h^2$ rows together.
The sum in this basis is $2^{O(h)}$-sparse, since each term simply
translates the data and applies a weighted partial permutation on other
indices. Then undo the common change.

\topic{Second calculation}
We can also sum products of $E=F'F$ on separate slots. Each term can now
include a product $K$ of at most $h$ prescribed phases, provided there
are enough erasures to pack all terms on disjoint digit labels.
Precisely, index the terms by $i$, including the choice $B_i$ of rows
but \emph{before} expanding the digits. If term $i$ has $s_i$ erasures
we require
\[
                             \sum_i\eta^{s_i}\le1 .
\]
Let $F_i,F_i'$ be the products of $F,F'$ on the erased slots and $P_i$
the coefficient on controls. There are $\eta^{s_i}p^{h^2}$ digit labels
left after $F_i$. Choose injections $J_i$ of these labels into the
original digit labels with disjoint ranges. Compute
\[
     A_0:=\sum_i R_{B_i}J_i F_i,\qquad
     B_0:=\sum_i R_{B_i}F_i'J_i^\tr .
\]
Use the first calculation on both sums. Indeed, fixing the digit entries
of $F,F'$ still leaves a single $D_c$ per affected row, and the digit
maps including the injections are partial permutations.

In between, on the range of $J_i$, apply $P_i K_i X_{B_i}$, where
$X_{B_i}$ flips the markers in $B_i$. Give zero elsewhere. The digit
label specifies which phases to use. Put phase number $r$ on row $r$,
padding with trivial phases. Use the same supported pair $u,v$
in~\eqref{eq:triple} for every phase. Each of the three steps now uses
one common change of basis on all rows, a translation specified by the
digit and cell labels, and the inverse change. The triple restores the
cells. The disjoint ranges force the same $i$ on return. Since
$R_{B_i}X_{B_i}R_{B_i}=R_{B_i}$, the result is exactly $\sum_i R_{B_i}
P_i K_i F_i'F_i$.

\topic{Cost and errors}
Both calculations use a bounded number of layers of $F_G^{\otimes h^2}$
and of $2^{O(h)}$-sparse matrices. They use $O(h^2\log |G|)$ bits for
the cells and $2^{O(h)}$ other bits, including the bits for the signed
permutations.

Use the same triangular computation for each call to $F_G^{\otimes
h^2}$, keeping all choices independent of the control coefficients, even
when a coefficient is zero. Expand the circuit as a sum of products,
treating each exact sparse call as its matrix. Cross terms in an
anticommutator may survive below the diagonal. Even then, both orders
use every factor position once. Thus each product contains exactly one
$P_i$, either in the coefficient group or in the middle of the second
calculation. All other operations are independent of the controls. In
particular, restricting the $P_i$ restricts the entire computed map. The
only operations on the data are translations, so every data frequency is
preserved even in the errors. In particular, whenever the exact answer
is $\sum_j P_j K_j$ and the coefficients used are scalar multiples of
the $P_j$, we get \eqref{eq:error}.

\subsection{Putting the calculations together}
\begin{proof}[Proof of Lemma~\ref{lem:shared}]
Use Lemma~\ref{lem:majority} with $h=2q$ and $e=\floor{q/2}$, and the
two calculations with $G=\F_2^b$. Fix $j$ and a row choice $B$. For each
sign $k_t$ of $K_j$ write $C^{(B)}_{s,t}=k_t(I-E^{(B)}_{s,t})$ for the
operator on row $b_B(s)$ using the lists of $k_t$. We can substitute
these into $f$ since each monomial uses at most one operator per slot.
Every column occurs an odd number of times, so every product of signs is
$K_j$. Hence~\eqref{eq:maj} gives
\[
 R_B f(C^{(B)})-
 \sum_{|v|>q/2} c_v R_B K_j\prod_{(s,t)\in v}E^{(B)}_{s,t}
                 = R_B K_j .
\]
Multiply by $P_j$ and sum over $j,B$. Compute the first term by the
first calculation and the subtracted terms by the second. There are at
most $2^q 2^h 8^h=2^{9q}$ error terms, including the choices of rows.
Take $a=32$ so $\eta\le 2^{-18}$. Hence $2^{9q}\eta^{q/2}\le1$ and the
packing fits. Restoring the markers gives the desired sum. The common
transforms are $F_G^{\otimes h^2}=H_{4q^2 b}$, and all coefficients used
in the construction are rational.
\end{proof}

\section{A triangular batch of Kronecker products}\label{sec:wide}

We prove Lemma~\ref{lem:wide}. We can apply Lemma~\ref{lem:prod} over
$\mathbb C$ since it uses only commutation and the involution
identities.

The factors $B_1,\ldots,B_m$ act on separate indices, so they commute.
Lemma~\ref{lem:prod} reduces us to products of $O(b)$ factors. Simply
multiplying the sparsities and summing over the terms of a shear gives
sparsity $2^{O(b^2)}$, and hence cost $O(b^2)$ by Lemma~\ref{lem:sharp}.
To save a factor of $\sqrt b$, we follow Ye~\cite[Section~16]{Ye}
and move all the factors through one common register $W$.

\begin{lemma}[One register]\label{lem:onecut}
Let $A$ be a complex matrix of order $2^b$ and let $W$ be a $b$-bit
register, where $b\ge1$. With $O(b)$ further bits we have
\[
        I_W\otimes A\otimes I=\sum_{h=1}^{Cb} U_h V_h
\]
for an absolute integer $C$. Call all indices other than $W$
\emph{external}, and let $D$ be their initial number of possible values.
\begin{enumerate}
\item $V_h$ maps the external indices to at most $CD2^{-h}$
values and $U_h$ maps them back. Both maps keep a work index $W$ at each
end. Only the full sum has to restore $W$.
\item For either map, fixing an external input leaves at most
$2^{C\sqrt{bh}}$ possible external outputs, even allowing \emph{all}
values of $W$. The same bound holds with input and output reversed.
\end{enumerate}
\end{lemma}

\begin{proof}
To apply $A$ on index $x$, exchange $x$ with the work index $w$, apply
$A$ there, and exchange back. Each exchange uses three bitwise
additions,
\[
 (x,w)\ \longmapsto\ (x,w+x)\ \longmapsto\ (w,w+x)\
       \longmapsto\ (w,x).
\]
Only the middle addition changes an external index. It is the product of
$b$ commuting flips of bits of $x$, each conditioned on the
corresponding bit of the work register.

For each middle addition use the path graph of
Appendix~\ref{sec:product} before marking vertices, with the same extra
control bits for both exchanges. Give all other vertices height one.
Every height is $O(b)$ since each tested set has $O(b)$ bits.

Cut each path the first time it reaches its maximum height $h$. Let
$V_h$ sum the paths to a cut vertex of height $h$ with all earlier
heights strictly smaller, and $U_h$ sum the paths from that vertex with
all later heights at most $h$. Thus the product $U_hV_h$ counts each
path of maximum height $h$ exactly once.

For $h=1$ the cut is at the start. For $h>1$, counting the position as
part of the external index, the number of possible cuts is at most
\[
              2D\sum_z p_z(h-1)=O(D2^{-h})
\]
by~\eqref{eq:prodheight}, where the factor two counts the exchanges.
Here we used $p\le p^{1/3}$ for $0\le p\le1$.

By~\eqref{eq:prodlength}, each side of the cut has $O(\sqrt{bh})$ steps.
Ignoring $w$, a controlled flip has just two possibilities in either
direction, and applying $A$ leaves all external indices alone. Thus in
either direction $O(\sqrt{bh})$ bits of choices specify the other
external endpoint, as desired.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:wide}]
Put $k:=C_1 b$ for a sufficiently large absolute integer $C_1$. Each
shear in Lemma~\ref{lem:prod} asks us to add at most $2^k$ products of
length at most $k$ with weighted partial permutations on the controls.
Work only on the controls touched by this shear. Give each axis its own
extra bits of Lemma~\ref{lem:onecut} and use one common $b$-bit register
$W$.

\topic{Nesting the products}
Fix one product and number its axes $1,\ldots,\ell$ in order. Write
$P_i:=B_i\cdots B_\ell$ and $P_{\ell+1}:=I$, omitting identity factors.
Using Lemma~\ref{lem:onecut} on $B_i$ gives
\[
           P_i=\sum_h U_{i,h} P_{i+1} V_{i,h}.
\]
Indeed, $P_{i+1}$ acts as the identity on $W$ and on the external
indices of axis $i$, so we can move it inside the sum. This is Ye's
nesting identity~\cite[Equation~(16.2)]{Ye}. After $j$ steps a term has
the form
\[
    U_{1,h_1}\cdots U_{j,h_j}\, P_{j+1}\, V_{j,h_j}\cdots V_{1,h_1}.
\]
Put $H:=h_1+\cdots+h_j$. Each $V_{i,h_i}$ changes a new external index,
so the middle product acts on relative volume at most $C^j2^{-H}$. For
large $H$ we can afford to apply it directly.

\question{When should we stop}
Stop as soon as $H>Ak$ or the product is exhausted, for a large absolute
integer $A$. In either case $H\le Ak+Cb=O_A(k)$. For fixed heights, by
Lemma~\ref{lem:onecut} and Cauchy--Schwarz, the two sides together
contribute at most
\[
        2^{2C\sum_i\sqrt{bh_i}}\le2^{2C\sqrt{bjH}}
                              =2^{O_A(k\sqrt b)}
\]
choices of external indices per row or column. We pay for the final work
index only once, a factor of $2^b$. There are $2^{O_A(k)}$ possible
prefixes since their partial sums form a subset of $[Ak+Cb]$. Thus each
side has the same sparsity bound even over all prefixes and all $2^k$
products.

If $H\le Ak$, the middle product is the identity. Sum all such terms,
including their control coefficients, into one sparse map. For $H>Ak$,
use three steps for all products together.
\begin{enumerate}
\item Apply all the right sides, keeping a separate array for
each product and prefix.
\item On each array apply the remaining product $P_{j+1}$ and the
control coefficient directly.
\item Apply the left sides and sum their outputs.
\end{enumerate}
The first and last steps are sparse by the same count. To sum the
relative volumes $C^j2^{-H}$ in the middle step, pad each prefix with
zeros to length $k$. This gives a total of at most
\[
       2^k\, 2^{-Ak/2}\left(1+C\sum_{h\ge1}2^{-h/2}\right)^k.
\]
Indeed, we used $2^{-H}\le 2^{-Ak/2}2^{-H/2}$ and summed the remaining
weights independently. Choosing $A$ large makes this at most $2^{-3k}$.
Thus the direct calculation costs $O(k2^b2^{-3k})=O(1)$ since $b\le k$.

Apply Lemma~\ref{lem:sharp} to the three sparse maps, extending each by
zeros to a square matrix. Each costs $O(k\sqrt b)$ per entry on the
affected controls. By the two counts at the end of
Section~\ref{sec:clusters}, the overhead is only $O(\sqrt{k\sqrt
b})=O(b^{3/4})$ per entry. The fractions of affected controls sum to
$O(1)$ over the shears by Lemma~\ref{lem:prod}. All dimensions and the
product of all batch sizes are elementary in $b$, as desired.
\end{proof}

\section{Sharing Fourier transforms}\label{sec:abelshare}

For the Walsh--Hadamard transform we used the fact that a monomial with
three entries from one column gives $k^3=k$. For a general phase we can
correct this term by multiplying by $k^{-2}$. This explains our last
choice of lengths in Section~\ref{sec:smooth}. If $k$ has order eight,
for instance, $k^{-2}$ has order four. Repeating this step twice more
leaves only factors of one.

We prove Lemma~\ref{lem:abelshare} from Section~\ref{sec:abelianstep}.

\begin{proof}
Put $d:=2^{20}$, so $d^\ell=L$. At level $i$ divide each multiplicity in
$G$ by $d^i$ to obtain $G_i$. Fix a decomposition $G_i=G_{i+1}^d$ by
partitioning the coordinates of each order into $d$ equal parts. Each
summand asks for a product of $q$ factors $k_t$ on lists in $G_i$,
padded with ones as needed. Each is a phase raised to $(-2)^i$, which we
get by scaling its first list. At level $\ell$ all factors are one and
we simply apply the sparse sum of coefficients.

\topic{Correcting each monomial}
For $i<\ell$ use the two calculations in Section~\ref{sec:abelrows} with
$h:=q+2\floor{q/d}$ slots. We fix the choice of rows for now and omit it
from the notation. Write the majority polynomial as $f(x)=\sum_v
b_v\prod_{(s,t)\in v}x_{s,t}$. If monomial $v$ uses column $t$ exactly
$1+2a_t$ times, put
\[
               L_v:=\prod_t (k_t^{-2})^{a_t}.
\]
Since each row occurs at most once, $\sum_t a_t\le(h-q)/2\le q/d$. Use
$C_{s,t}=k_t(I-E_{s,t})$ as before. For $K=\prod_t k_t$ we get
\[
 \sum_v b_v L_v\prod_{(s,t)\in v}C_{s,t}
       = K f(1-E)
       = K+\sum_{|u|>q/d} c_u K\prod_{(s,t)\in u}E_{s,t}.
\]
The first equality holds term by term since
$k_t^{1+2a_t}(k_t^{-2})^{a_t}=k_t$. For the second, use
Lemma~\ref{lem:majority} with $e=\floor{q/d}$. Compute the error sum by
the second calculation. For the left side we need a way of including
$L_v$ in the first calculation.

\topic{Two smaller sums}
Drop the factors from padding slots. Split each remaining occurrence of
$k_t^{-2}$ into $d$ factors on $G_{i+1}$. There are at most $q$ factors
in all, now raised to $(-2)^{i+1}$. There are $qd^{i+1}$ possible pieces
for each original summand. Specifying $q$ of them directly could take
more than $O(q)$ bits. We divide them into two lists, padding each with
ones. We show below that $O(q)$ bits suffice to specify either list. We
now want a sum of the form
\[
              \sum_p U_p K_{l(p)} K_{r(p)},
\]
where $p$ specifies the summand, monomial and choice of rows. Here $U_p$
includes the $C$'s, markers and coefficient, while $l(p),r(p)$ specify
the two lists. On separate new bits take two independent families of
signed permutations as in Section~\ref{sec:abelrows}. Compute
\[
  W:=\sum_p\gamma_{l(p)}\gamma'_{r(p)}U_p,\quad
  Y:=\sum_l\gamma_l K_l,\quad Y':=\sum_r\gamma'_r K_r.
\]
Compute $W$ by the first calculation and $Y,Y'$ recursively, including
each distinct label once in its sum. With $\{A,B\}:=(AB+BA)/2$, our
answer is $\{\{W,Y\},Y'\}$. Indeed, each $K$ is scalar at fixed data
frequency, so the two anticommutators keep exactly the matching left and
right lists.

\topic{Why two lists suffice}
Draw a tree for each of the original $q$ phases of summand $j$. The $d$
children of a node are the pieces we get when we split it. At level $i$
a list consists of nodes at depth $i$, with possible repetitions. The
order is immaterial. Keep only these nodes and their ancestors. We
maintain at most $2q$ nodes in all.

Indeed, we start with $q$ roots. To form the next correction, discard
unused branches and add at most $q$ children. Visit the resulting at
most $3q$ nodes in depth-first order, visiting each parent before its
children. Put the requested leaves among the first $2q$ nodes in one
list and the rest in the other, keeping all copies of a leaf together.
The first $2q$ nodes contain all ancestors for the first list. For the
second, we need at most $q$ remaining nodes plus the ancestors at the
cut. These lie on one path, so there are at most $\ell\le\log q$ of
them.

We can now specify a list with $O(q)$ bits at every level. Record $j$,
the chosen roots, the children present at each node ($d$ is constant),
and the multiplicities of the leaves in unary, which sum to at most $q$.
The fixed partitions of the coordinates determine the lists from these
labels. Thus either recursive sum has $2^{O(q)}$ terms, as allowed in
Section~\ref{sec:abelrows}.

\topic{Bounding the cost}
There are $2^{O(q)}$ possible lists. Including the choices of rows and
the at most $8^h$ terms in $f(1-E)$ still gives at most $2^{Cq}$ terms
for a constant $C$ independent of the digit size. Each error has more
than $q/d$ erasures, so choosing the digit parameter $a$ large enough
that $2^C(2/3)^{a/d}\le1$ ensures the packing fits.

The two anticommutators use four calls to $Y$ and two to $Y'$. Including
repetitions to restore the markers, each computation makes at most
$D:=6\ceil{16\e}$ calls to the next level. At level $i<\ell$ we thus use
$O(D^i)$ layers of transforms on $G_i^{h^2}$, of width $h^2b/d^i$
between $4q^2b/L$ and $4q^2b$ since $d^i\le L/d$ and $q\le h\le2q$.
Since $D<\sqrt d/2$, the sum of square roots of all widths is
\[
                O\left(h\sqrt b\sum_{i<\ell}(D/\sqrt d)^i\right)
                       =O(q\sqrt b).
\]
In particular the cells take $O(q^2b)$ bits in all. There are
$O(D^\ell)=q^{O(1)}$ calls, so the remaining bounds follow from
Section~\ref{sec:abelrows}. As there, fix all choices independently of
the $P_j$. Each expanded product uses one coefficient, in $W$ or in the
packed calculation, and the data undergo only translations.
Hence~\eqref{eq:error} continues to hold.
\end{proof}

\clearpage
\markboth{References}{References}
\phantomsection


\addcontentsline{toc}{section}{References}
\begingroup
\begin{thebibliography}{Ope26b}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\bibitem[AR23]{AR}
Josh Alman and Kevin Rao.
\newblock Faster Walsh--Hadamard and discrete Fourier transforms from matrix non-rigidity.
\newblock In \emph{STOC}, pages 455--462, 2023.
\newblock \href{https://arxiv.org/abs/2211.06459}{arXiv:2211.06459}.

\bibitem[Beb26]{Beb}
Joseph Bebel.
\newblock Uniform quantitative exact DFT.
\newblock Big O Speedrun, submissions \href{https://github.com/josephbebel/exact-dft-quantitative-proof/blob/0be052aa3dbf6a9f23a7694354d52d4c564945e7/Submission.lean}{no.~238}, \href{https://github.com/josephbebel/exact-dft-quantitative-proof/blob/43b584ea43e167c965f0c842eafaad9c66f901fe/Submission.lean}{no.~239},
\href{https://github.com/josephbebel/exact-dft-quantitative-proof/blob/0278c3536b4539ef4b26e63a371c6041b5479c61/Submission.lean}{no.~241} and \href{https://github.com/josephbebel/exact-dft-quantitative-proof/blob/96cf5ad12ff5c6d7b252624aa708ad9899cfdab8/Submission.lean}{no.~365}, December 2026.
See the \href{https://github.com/josephbebel/exact-dft-quantitative-proof/blob/96cf5ad12ff5c6d7b252624aa708ad9899cfdab8/Submission/Cube/Algebra.lean\#L6-L26}{matrix identity} and
\href{https://github.com/josephbebel/exact-dft-quantitative-proof/blob/96cf5ad12ff5c6d7b252624aa708ad9899cfdab8/Submission/Cube/ThreePass.lean\#L10-L32}{three passes} in no.~365.

\bibitem[Blu70]{Blu}
Leo I. Bluestein.
\newblock A linear filtering approach to the computation of discrete Fourier transform.
\newblock \emph{IEEE Transactions on Audio and Electroacoustics}, 18(4):451--455, 1970.

\bibitem[CT65]{CT}
James W. Cooley and John W. Tukey.
\newblock An algorithm for the machine calculation of complex Fourier series.
\newblock \emph{Mathematics of Computation}, 19(90):297--301, 1965.

\bibitem[Goo58]{Good}
I. J. Good.
\newblock The interaction algorithm and practical Fourier analysis.
\newblock \emph{Journal of the Royal Statistical Society, Series B}, 20(2):361--372, 1958.

\bibitem[Kar26a]{Kar8}
Halit Ziya Kartal.
\newblock Exact DFT, version 8.
\newblock Big O Speedrun, \href{https://github.com/bigospeedrun/verifier/tree/8364a084dd6c6362882852b6d12f428f6f723176/submissions/dft/halitziyakartal-halitziyav8-half}{PR~228} and
\href{https://github.com/HalitZiyaKARTAL/bigO-dft-verifier/blob/8364a084dd6c6362882852b6d12f428f6f723176/submissions/dft/halitziyakartal-halitziyav8-half/Submission.lean}{all-exponents theorem}, November 2026.

\bibitem[Kar26b]{Kar9}
Halit Ziya Kartal.
\newblock Exact DFT, version 9.
\newblock Big O Speedrun, \href{https://github.com/bigospeedrun/verifier/blob/d618465480b544b68a06073c71b26d2d83210803/submissions/dft/halitziyakartal-halitziyav9-prelogception2/Submission.lean}{PR~367}, December 14, 2026.

\bibitem[Kar26c]{Kar10}
Halit Ziya Kartal.
\newblock Exact DFT, versions 10 and 11.
\newblock Big O Speedrun, \href{https://github.com/bigospeedrun/verifier/blob/711db82178af98beddcb5a8b2be5a0ec9388b075/submissions/dft/halitziyakartal-halitziyav10-logception2/Submission.lean}{PR~398} and \href{https://github.com/bigospeedrun/verifier/tree/41edfc98331018ccae7a92b926464c55edaa0906/submissions/dft/halitziyakartal-halitziyav11-logception2}{PR~440}, December 2026.
See the \href{https://github.com/bigospeedrun/verifier/blob/711db82178af98beddcb5a8b2be5a0ec9388b075/submissions/dft/halitziyakartal-halitziyav10-logception2/Submission/Hinge.lean\#L82-L95}{walk},
\href{https://github.com/bigospeedrun/verifier/blob/711db82178af98beddcb5a8b2be5a0ec9388b075/submissions/dft/halitziyakartal-halitziyav10-logception2/Submission/PencilData.lean\#L184-L415}{block sums} and
\href{https://github.com/bigospeedrun/verifier/blob/711db82178af98beddcb5a8b2be5a0ec9388b075/submissions/dft/halitziyakartal-halitziyav10-logception2/Submission/JointRate.lean\#L327-L342}{signed flips} in version~10.

\bibitem[Kar26d]{Kar12}
Halit Ziya Kartal.
\newblock Exact DFT, Logception3.
\newblock Big O Speedrun, \href{https://github.com/bigospeedrun/verifier/blob/226a6fe96cf2a5bc57a755bbc03f206f80422ecc/submissions/dft/halitziyakartal-logception3/Submission.lean}{PR~450}, December 28, 2026.
\href{https://github.com/bigospeedrun/verifier/pull/450\#issuecomment-8160280752}{Credits} to Joseph Bebel and Max Petersen.

\bibitem[Kar26e]{Kar13}
Halit Ziya Kartal.
\newblock Exact DFT, Logception4.
\newblock Big O Speedrun, \href{https://github.com/bigospeedrun/verifier/blob/381102d607a71ab4c2de52fad2de2afa74dcbd43/submissions/dft/halitziyakartal-logception4-prepolish/Submission.lean}{PR~453}, December 30, 2026.
See \href{https://github.com/bigospeedrun/verifier/blob/381102d607a71ab4c2de52fad2de2afa74dcbd43/submissions/dft/halitziyakartal-logception4-prepolish/Submission.lean\#L381-L396}{\textit{Race.logception4} and \textit{Race.bound}}.

\bibitem[Mam26]{Mam}
Nil Mamano.
\newblock \href{https://bigospeedrun.com/exact-dft}{Big O Speedrun, exact discrete Fourier transform}.
\newblock Leaderboard and model, accessed December 30, 2026.

\bibitem[Mor73]{Mor}
Jacques Morgenstern.
\newblock Note on a lower bound on the linear complexity of the fast Fourier transform.
\newblock \emph{Journal of the ACM}, 20(2), 305--306, 1973.

\bibitem[OK26]{OK}
OpenAI and Vladislav Kuznetsov.
\newblock Exact DFT from the binary Walsh kernel.
\newblock Big O Speedrun, \href{https://github.com/bigospeedrun/verifier/blob/6141fafb0e24c7fbbf3ace167134803f0331a91d/submissions/dft/ananasclassic-binary-kernel/Submission.lean}{PR~223} and
\href{https://github.com/bigospeedrun/verifier/blob/0a9ca7a9eec0f5324460f3dcf775f6bddc34d195/submissions/dft/ananasclassic-binary-kernel/Submission/Frontier223.lean}{Frontier223}, November 2026.
With work by Gigabyte0x1337.

\bibitem[Ope26a]{Geom}
OpenAI.
\newblock \href{https://github.com/openai/math/blob/main/preprints/Euclidean-geometry-in-the-asymptotic-spectrum-of-tensors-November-24-2026/paper.pdf}{Euclidean geometry in the asymptotic spectrum of tensors}.
\newblock Nov.~24, 2026.

\bibitem[Ope26b]{Fourier}
OpenAI.
\newblock \href{https://github.com/openai/math/blob/main/preprints/The-logarithmic-exponent-of-finite-Fourier-transforms-November-24-2026/paper.pdf}{The logarithmic exponent of finite Fourier transforms}.
\newblock Nov.~24, 2026.

\bibitem[Spi26]{Spin}
Luka Spinoti.
\newblock Refined analysis of Kartal's version 9 for the exact DFT.
\newblock Big O Speedrun, submission \href{https://github.com/LSpinoti/dft-bound/blob/47896b07c31439b15792ca3e6d421cbc111782c2/Submission.lean}{no.~397}, December 17, 2026.

\bibitem[Wei13]{Weibel}
Charles A. Weibel.
\newblock \emph{The K-book: An Introduction to Algebraic K-theory}.
\newblock American Mathematical Society, 2013.

\bibitem[Ye26]{Ye}
Lixi Ye.
\newblock \href{https://arxiv.org/abs/2612.27217v1}{Depth--size tradeoffs for the Walsh--Hadamard transform}. Preprint, 2026.
\end{thebibliography}
\endgroup
\end{document}